\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\IfFileExists{microtype.sty}{\usepackage[protrusion=false,expansion=false]{microtype}}{}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Primitive Genera and Stable Classification of Integral Composition Tensor Networks},
 pdfauthor={Chunqing Liu and Chuyu Liu},pdfsubject={Arithmetic tensor geometry}}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Af}{\mathbb A_f}
\newcommand{\T}{\mathbb T}
\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cL}{\mathcal L}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathfrak S}
\newcommand{\aux}{\mathrm{aux}}
\newcommand{\st}{\mathrm{st}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\mm}{\mathbf m}
\newcommand{\nn}{\mathbf n}
\newcommand{\kk}{\mathbf k}
\newcommand{\ta}{\mathbf t}
\newcommand{\aaA}{\mathbf a}

\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Gen}{Gen}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\nrd}{nrd}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\proj}{proj}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Trd}{Trd}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\tors}{tors}

\title{Primitive Genera and Stable Classification of Integral Composition Tensor Networks}
\author{Chunqing Liu\qquad Chuyu Liu}
\date{}
\allowdisplaybreaks[2]

\begin{document}
\maketitle

\begin{abstract}
We study integral forms of composition on ordered three-colour triangle
networks. Two forms are stably equivalent if independent coherent matrix
repetitions make them integrally isomorphic. The edge lattices may be
glued across rational components. Unlike finite-family normalizations, our minimum datum is attached to a single integral form. We construct from one form a unique
marked genus of minimum ranks, using its rational adjoints and the
multiplicities of the local regular modules. Stable classes over this
genus form a torsor under a finite quotient of the adelic characters
of the reduced support. Only the transports induced by rational
identifications of the local data are used when markings are forgotten.
We give a second description by projective categories with a cyclic
pairing and positive rational Grothendieck rays. Exact integral division
of a given form is measured by the regular classes of its adjoint
corners in integral \(K_0\). A largest removable profile always exists.
For each \(N\) there is a form with at least \(N\) pairwise
nonisomorphic primitive roots of distinct ranks. We determine all profiles giving primitive
roots and describe the fibres of the stable classification.
\end{abstract}



\section{Introduction}\label{sec:intro}

Suppose that a matrix of integral linear maps is written in equal blocks.
The block size may have been imposed by the choice of coordinates.
If the maps act on several lattices at once, the existence of the same
matrix units on all incident lattices is an arithmetic condition. Even
when it holds at every finite prime, the original integral model may
admit no such decomposition. The distinction is particularly visible
for the action of an order on a projective module.

Let \(O=\Z[\sqrt{-5}]\) and \(I=(2,1+\sqrt{-5})\). Write \(L(P)\)
for the action \(P\times O\to P\). The integral tensor \(L(O^4)\) can be
obtained from \(L(O)\) by four repetitions at the first vertex. It can
also be obtained from \(L(O\oplus I)\) by two. Both starting tensors
are indivisible. The first has rank one and the second has a determinant
class which is not a square. The same phenomenon occurs with arbitrarily
many terminal ranks, as we show in Section~\ref{sec:examples}.

We work with the composition networks of \cite[\S2 and \S3.1]{P10}. Rationally
they are sums of matrix compositions indexed by triangles of a finite
three-colour complex $\Delta$. Vertices have positive ranks over number division
algebras. All three tensor sites are ordered. Each site carries a full
integral lattice, which may impose congruences between different edges
and even between different rational components. No assumption of
projectivity is made on a site lattice. The precise conventions,
including the treatment of null summands, are in
Section~\ref{sec:intrinsic}.

An integral block \(C\) is a set of rational vertices of one colour that
cannot be separated by integral characteristic projectors in the
semisimple image of the balanced adjoint order. In bilinear notation the three full site lattices obey
\begin{equation}\label{eq:p11-net}
\mu(x,y)_{ik}=\sum_{j:ijk\in\Delta}x_{ij}y_{jk},\qquad \mu(L_{12},L_{23})\subseteq L_{13}.
\end{equation}
A legal profile
\(\mm=(m_C)_C\) assigns a positive integer to each block. The coherent
amplification \(T^\mm\) repeats copies at the vertices and contracts
the intervening matrix indices. We ask when
\begin{equation}\label{eq:relation}
T\sim_{\st}T'
 \quad\Longleftrightarrow\quad
 T^\mm\simeq_{\Z}(T')^\nn
 \quad\text{for some legal \(\mm,\nn\)} .
\end{equation}
The two profiles may be different. Even for the same tensor a
permutation of the blocks can change a numerical profile.

\subsection{A minimum genus}

Let \(r_v\) be the rational rank at a vertex \(v\). For a lift \(e_C\)
of an integral block let \(\Lambda_C=e_C E_c e_C\), where \(E_c\)
is the integral balanced adjoint order at its colour. At a finite prime
write the semisimple residue ring of
\(\Lambda_{C,p}=\Lambda_C\otimes\Z_p\) as a product of matrix rings
of sizes \(n_{C,p,i}\). Put
\begin{equation}\label{eq:scale}
a_C(T)=\gcd\bigl(\{r_v:v\in C\}
                \cup\{n_{C,p,i}:p\ \text{finite},\ i\}\bigr).
\end{equation}
Only finitely many primes can change the rational gcd. The marking
retains the rational vertex labels and component centres. Local
comparisons in a marked genus respect all the induced local factors.

\begin{theorem}[Stable classification]\label{thm:main}
For the concise ordered composition networks of Section~\ref{sec:intrinsic},
and for their presentations with a fixed ordered triple of null ranks,
the relation \eqref{eq:relation} is an equivalence relation.
If null summands are retained, their three ordered ranks are recorded
in addition to the data below. From one
model \(T\) one obtains the following data.
\begin{enumerate}
\item There is a unique marked genus \(\Theta(T)\) at ranks
\(r_v/a_C(T)\) whose repetition by \(\aaA(T)\) agrees with \(T\)
rationally and at every finite prime. Its own scales are all one.
Every marked genus with this minimum is obtained uniquely by
specifying a positive profile of scales.
\item Let \(\Delta_\lambda\) denote the connected components of the
intrinsically reduced support, with centres \(F_\lambda\). Put
\begin{equation}\label{eq:p11-characters}
\begin{aligned}
\T_f&=\prod_\lambda\Hom\bigl(H_1(\Delta_\lambda,\Z),\mathbb A_{F_\lambda,f}^{\times}\bigr),\\
\T_0&=\prod_\lambda\Hom\bigl(H_1(\Delta_\lambda,\Z),F_\lambda^\times\bigr).
\end{aligned}
\end{equation}
Each minimum datum \(\Theta\) has a canonical torsor \(\cP_\Theta\)
under the finite abelian group
\begin{equation}\label{eq:p11-display-04}
\cH_\Theta=\T_f/\bigl(\T_0\,\chi(K_\Theta)\bigr),
\end{equation}
where \(\chi\) is the scalar character of a marked comparison and
\(K_\Theta\) stabilizes the three actual local lattices simultaneously.
The completions of \(T\) determine a point \(\eta_T\in\cP_{\Theta(T)}\).
Every point occurs.
\item The pairs \(\cS(T)=(\Theta(T),\eta_T)\) form objects of an action
groupoid. An arrow is a single rational identification of the labelled
support and coefficients which matches every marked local orbit and
whose induced transport carries the specified point to the specified
point. Then
\begin{equation}\label{eq:main}
T\sim_{\st}T'\quad\Longleftrightarrow\quad
 \cS(T)\simeq\cS(T').
\end{equation}
\end{enumerate}
\end{theorem}

For presentations with null summands, the three null ranks must also be retained: stable equivalence requires those ranks to agree. The minimum in the first assertion is a genus. A particular model may
have no integral root in that genus. The torsor in the second assertion
will be constructed directly from a family of local lattices, before
any stable identifications are made. The restriction on the arrows in
the third assertion is essential. If arbitrary affine maps of torsors
were allowed, translation would identify every two points over a fixed
minimum datum.

\subsection{Actual integral roots}

For an order \(\Lambda\) write \(K_0(\Lambda)\) for the Grothendieck
group of finitely generated projective right modules, and
\begin{equation}\label{eq:p11-classkernel-intro}
\Cl(\Lambda)=\ker\left(K_0(\Lambda)\longrightarrow
                              \prod_p K_0(\Lambda\otimes\Z_p)\right).
\end{equation}
For the orders used here this is the classical finite locally free
class group. A root of profile \(\ta\) is an integral model \(U\)
together with the existence of an isomorphism \(U^\ta\simeq T\),
the profile being transported to the blocks of \(T\). Call \(T\)
\emph{primitive} if only the unit profile can be removed.

\begin{theorem}[Exact division]\label{thm:roots-intro}
There is a canonical obstruction
\begin{equation}\label{eq:p11-display-07}
\beta_C(T)\in\Cl(\Lambda_C)/a_C(T)\Cl(\Lambda_C)
\end{equation}
at each integral block. A root of profile \(\ta\) exists if and only if
\(t_C\) divides \(a_C(T)\) and \(\beta_C(T)\) vanishes modulo
\(t_C\Cl(\Lambda_C)\) for every \(C\). Equivalently,
\begin{equation}\label{eq:p11-display-08}
[\Lambda_C]\in t_C K_0(\Lambda_C)\qquad\text{for all }C.
\end{equation}
The removable profiles are the divisors of a largest profile. Those
which give at least one primitive root form an interval under
componentwise divisibility, with the endpoints of
Theorem~\ref{thm:interval}.
\end{theorem}

We prove this by constructing projective representatives and cancelling
a stably free module after a change of rings. This places cancellation
at rank at least two. The actual rank-one class sets survive in the
description of the integral representatives in
Section~\ref{sec:fibres}. We also give a different complete invariant in
Section~\ref{sec:categorical}. It uses three projective categories,
their integral bimodule functors, and the cyclic pairing. Each integral
block carries a positive rational ray in \(K_0\). In this formulation
the proof of completeness requires neither strong approximation nor
a class-number formula.

\subsection{Relation to previous work}

The stable holonomy quotient for a fixed marked genus was obtained in
\cite[Theorem~4.5]{P10}. The comparison theorem
\cite[Theorem~4.7]{P10} already allows an arbitrary finite collection
of marked genera, hence any given pair of inputs. Its rank
normalization goes upwards, to a common multiple depending on that
collection. Here the ranks in \eqref{eq:scale} instead determine a
minimum genus attached to a single input. This gives a parametrization
of all levels above that genus and a separate question of descent to
an actual integral root. Theorem~\ref{thm:main} uses the intrinsic
support and character calculations of \cite{P10}. We include the
arguments needed for their use with different ranks and arbitrary
integral gluing.

Classical antecedents include the arithmetic of lattices over orders,
power cancellation, the genus of an object in an additive category
and Morita condensation of bilinear maps
\cite{Jacobinski,Guralnick,Drozd,Wilson}. We use the established class
group and reduced-norm theorems \cite{Swan,Yu}. The contribution
studied here concerns the simultaneous tensor, the normalization of its
integral blocks, the compatibility of the three evaluated functors and
the structure of its integral roots. In Section~\ref{sec:earlier}
we specify which finer data recover the earlier comparison
constructions \cite{P9,P10}.

\section{Intrinsic profiles and the stable relation}\label{sec:intrinsic}

\subsection{The rational and integral models}

Let \(\Delta\) be a finite pure triangle complex on three ordered
colours, with a vertex of each colour in every triangle. For each
connected component \(\Delta_\lambda\) fix a finite-dimensional
division algebra \(D_\lambda\) with centre a number field \(F_\lambda\).
A vertex \(v\in\Delta_\lambda\) carries the right \(D_\lambda\)-space
\(D_\lambda^{r_v}\). For an oriented edge \(uv\) let
\(M_{uv}=\Mat_{r_u,r_v}(D_\lambda)\). The rational space \(V_{cd}\)
at consecutive colours \(c,d\) is the direct sum of the edge spaces
from \(c\) to \(d\), in cyclic order. The trilinear form is
\begin{equation}\label{eq:cyclic}
t(x,y,z)=\sum_{\lambda}\ \sum_{ijk\in\Delta_\lambda}
 \Tr_{F_\lambda/\Q}\Trd
                         (x_{ij}y_{jk}z_{ki}),
\end{equation}
where the inner reduced trace is taken on the appropriate square
matrix algebra over \(D_\lambda\). In bilinear notation the
\(ik\) output equals \(\sum_{j:ijk\in\Delta}x_{ij}y_{jk}\).
Use the trace pairing to identify its dual with \(V_{31}\).
Given full lattices \(L_{12},L_{23},L_{13}\), the third cyclic lattice
is the actual trace dual \(L_{31}=L_{13}^{\vee}\).
Thus \(t(L_{12},L_{23},L_{31})\subseteq\Z\) is exactly integrality
of the bilinear map. An isomorphism acts contragrediently on the
dual slot. All isomorphisms preserve the ordered sites.

Each rational slot is concise, meaning that its radical in the form
is zero. Indeed, testing a nonzero edge on the other two edges of
one triangle detects it by nondegeneracy of the trace and the span
of rectangular products. For a nonpure presentation first remove
edges in no triangle. The three resulting null ranks will always
be kept fixed. In each lattice the intersection with its rational
null space is saturated. Splittings of the free quotients show that
a comparison of the concise parts extends exactly when those three
ranks agree. An empty concise part has empty support and trivial
arithmetic torsor.

\subsection{Which vertices are intrinsic?}

From a presentation over a separable algebra separate the simple factors
and multiply the ranks by their respective matrix capacities. Split
each vertex along the connected components of its link. Each edge
chooses a unique copy at both ends, and every triangle lifts uniquely.
Merge same-colour vertices with identical links, adding their ranks.
The old faces are unions of full products of the resulting classes,
so ordinary matrix blocking realizes the merge. The resulting
\emph{reduced} complex has connected links and distinct same-colour
links. The actual lattices are transported along these rational
identifications.

At colour \(c\) the balanced adjoint algebra \(S_c\) acts on the
outgoing slot on the left and on the incoming slot on the right.
For example, a pair of operators at colour one satisfies
\(t(ax,y,z)=t(x,y,za)\), with opposite multiplication on the second
operator. Actions from the two ends of an edge commute. Moving them
to the other two arguments in either order gives the same value, and
concision gives equality of maps. An adjoint unit acts on the outgoing
slot and by its inverse on the incoming slot, giving a tensor
automorphism.

We recall the support calculation of
\cite[Theorem~2.1 and Lemma~2.2]{P10}. It gives
\begin{equation}\label{eq:shadow}
J_c=\rad S_c,\qquad
 A_c=S_c/J_c=\prod_{v\in c}\Mat_{r_v}(D_{\lambda(v)}).
\end{equation}
At the first colour take a quiver with arrows \(j\to k\) on the
opposite edges. For each vertex \(i\) put a one-dimensional right
division-space at its neighbours and zero elsewhere, with identity
arrows on its link and zero on other arrows. Denote this representation
by \(P_i\). The adjoint on each component is the endomorphism
algebra of \(\bigoplus_i P_i^{\oplus r_i}\). Indeed a pair of maps
for the block from \(h\) to \(i\) preserves the opposite node \(j\),
respectively \(k\), by testing a single triangle. For the resulting
maps \(A_j,C_k\), testing all \(y_{jk}\) gives
\begin{equation}\label{eq:p11-display-11}
{\bf1}_{ijk\in\Delta}\,z A_j(x)=
 {\bf1}_{hjk\in\Delta}\, C_k(z)x.
\end{equation}
On a common arrow, coordinate rows and columns show
\(A_j(x)=u x,\ C_k(z)=zu\) for one rectangular matrix \(u\).
If just one arrow occurs, its tested side must vanish.
These are exactly the quiver relations. The same tests eliminate
maps between disjoint components.

Each \(P_i\) has division endomorphism ring by connectedness, and
distinct links give nonisomorphic indecomposables. A composite
through a different type and back to the starting type vanishes.
Otherwise it would be invertible and its first map into a different
indecomposable would be a split monomorphism. Thus the off-diagonal
blocks form a nilpotent ideal, by expanding products into paths of
link types. The diagonal blocks give \eqref{eq:shadow} and a rational
section.

Primitive central factors of \eqref{eq:shadow} recover the vertices
and their weights. Lifts of a complete orthogonal family modulo a
nilpotent ideal are conjugate. For two families \(e_i,f_i\) with
equal images, \(\sum_i f_i e_i\) is congruent to one and intertwines
them. Having aligned the lifts, the corners recover the edge spaces
and the nonzero triple restrictions recover the triangles. The
actions of a component centre from either end of an edge agree.
The induced field map must therefore be common on that component.
A matrix-algebra identification gives an identification of division
algebras by a minimal corner. Conversely every such relabeling lifts
by reindexing and applying division-algebra maps on entries. Two
lifts of a fixed coefficient map on centres differ on the division
algebras by inner automorphisms, by Skolem--Noether.

A \emph{marked} map fixes the vertices and the component centres in
this description. An \emph{outer label} records the allowed support
and centre identifications. At a prime we use the expansion of the
rational support into local simple factors, including their new
capacities. A rational marking induces a marking on all those local
factors. Choosing unrelated permutations at different primes need
not give one rational label.

\subsection{Integral blocks and repetition}

Let \(E_c\) consist of the members of \(S_c\) preserving the two
incident lattices by inclusion. Put \(I_c=E_c\cap J_c\) and
\(R_c=E_c/I_c\subset A_c\). These are full orders in the corresponding
rational algebras, by clearing denominators, and the definitions
commute with completion by the linear balance and lattice conditions.
The kernel \(I_c\) is nilpotent. The central characteristic idempotents
of \(A_c\) belonging to \(R_c\) form a Boolean algebra. Its atoms
are our integral blocks \(C\), with idempotents \(\epsilon_C\).
They can meet different rational components. Choose orthogonal lifts
\(e_C\in E_c\) with sum one and put
\begin{equation}\label{eq:p11-display-12}
\Lambda_C=e_C E_c e_C,\qquad
 R_C=\epsilon_C R_c,\qquad A_C=\epsilon_C A_c.
\end{equation}
The map \(\Lambda_C\to R_C\) has nilpotent kernel.
For lifting idempotents one may iterate \(u\mapsto3u^2-2u^3\),
which squares the error ideal of \(u^2-u\). Lift successively in
complementary corners. The preceding intertwiner proves independence
of the lifts up to integral adjoint units.

A coherent repetition in a rational frame requires the first copies
to recover the original corner and every simultaneous partial
matrix unit to act integrally on its two incident slots. The unit from
copy \(b\) to copy \(a\) at colour \(c\) acts on exactly the vertices
with at least \(\max(a,b)\) copies. On the first copies, passing to
copy \(a\) and back forces the characteristic projector for
multiplicity at least \(a\) to be integral. Hence an intrinsic
profile is constant on each atom. Conversely for such a profile put
\begin{equation}\label{eq:amplification}
L_{CD}=e_C L_{cd} e_D,\qquad
 L^\mm_{cd}=\bigoplus_{\substack{C\subset c\\D\subset d}}
                       \Mat_{m_C,m_D}(L_{CD}).
\end{equation}
Each \(L_{CD}\) is an actual direct summand, since the two families
of projectors commute. The entire gluing inside that summand is
retained. Repeated entries contract cyclically along equal copy
indices. Balancing kills terms with unmatched blocks and proves
integrality. Conversely the partial units isolate each slice and
move it to and from its first corner. This forces
\eqref{eq:amplification}. A profile inside a merged vertex, or on
a specified presentation with additional ties, is a separate
operation with extra data.

\begin{lemma}[Block rule]\label{lem:blocks}
The adjoint of the repeated model at colour \(c\) is
\begin{equation}\label{eq:p11-display-14}
E_c^\mm=\bigl[\Mat_{m_C,m_D}(e_C E_c e_D)\bigr]_{C,D\subset c},
 \qquad R_c^\mm=\prod_{C\subset c}\Mat_{m_C}(R_C).
\end{equation}
The rational version replaces \(E_c,R_C\) by \(S_c,A_C\).
The atoms persist, nested profiles multiply, and isomorphisms
transport the operation on classes by their induced block bijections.
\end{lemma}

\begin{proof}
An adjoint commutes with the copy units at the other colours.
It therefore preserves the opposite endpoint blocks and acts
identically across the copies of each such block. For a supported
entry from a \(D\)-copy to a \(C\)-copy, test its balancing identity
on first copies at the other colours. Extending by zero off these
two blocks gives precisely a pair in \(e_C S_c e_D\).
Preservation of the incident lattices is exactly membership in
\(e_C E_c e_D\), by testing one supported entry in each slot.
Conversely such pairs give all entries of the repeated adjoint.
Reduction modulo the original radical is entrywise, with nilpotent
kernel and semisimple rational quotient. This gives the displayed
product and reflects membership of each characteristic projector
by a diagonal entry. Nested copies flatten by ordering their
pairs of indices.

An integral isomorphism matches the adjoint orders and thus the
atoms. Its transported lifts can be aligned by an integral
radical unit at every colour. The corrected map restricts to
the block summands and repeats on them. Different choices give
isomorphic results by the same conjugacy argument.
\end{proof}

\begin{proposition}\label{prop:transitive}
Independent legal repetition followed by integral isomorphism
defines an equivalence relation on unmarked integral models.
\end{proposition}

\begin{proof}
The unit profile and reversal suffice for reflexivity and symmetry.
Given \(X^{a}\simeq Y^{b}\) and \(Y^{c}\simeq Z^{d}\), take
\(u=\lcm(b,c)\) on the blocks of \(Y\), component by component.
Pull \(u/b\) back along the first block bijection and push \(u/c\)
forward along the second. Lemma~\ref{lem:blocks} gives two extended
comparisons with the same middle model \(Y^u\). Compose them.
\end{proof}

This uses transport of classes under a specified isomorphism. It
does not prescribe coherent repetitions of every arrow on a groupoid
without chosen projectors, an issue discussed in
\cite[Proposition~7.2]{P10}.

\section{Matrix units and the primitive marked genus}\label{sec:minimum}

\subsection{Integral corners}

A complete system of size \(s\) in a unital ring means elements
\(u_{ij}\) with \(u_{ij}u_{kl}=\delta_{jk}u_{il}\) and
\(\sum_i u_{ii}=1\). The identity in \(\Lambda_C\) is \(e_C\).

\begin{lemma}[Corner criterion]\label{lem:corners}
A root of profile \(\ta\) exists if and only if \(\Lambda_C\)
contains a complete system of size \(t_C\) for every block.
The same statement holds over the rationals and at a finite prime
with specified block shadows, even when they split locally.
\end{lemma}

\begin{proof}
The copy units of a repetition give the systems after aligning
the block projectors. Conversely write \(f_C=u^C_{11}\).
In the rational factor at \(v\in C\) the \(t_C\) diagonal terms
give isomorphic summands of the right \(D_{\lambda(v)}\)-space,
so \(t_C\mid r_v\) in this rational-field calculation. At a finite
completion replace these ranks by the capacities of the simple
local factors, and over \(\Z_p\) use the semisimple residue
multiplicities of Lemma~\ref{lem:local}. Choose a basis putting the systems into
standard position in the rational semisimple quotients. After
lifting the basis changes, systems \(u,v\) with the same images
modulo the radical are conjugate by
\(\sum_{C,i}v^C_{i1}u^C_{1i}\), which is congruent to the identity.
Changes at the three colours commute.

Restrict the cyclic lattices to the first-copy lattices
\begin{equation}\label{eq:p11-first-corner}
M_{cd}=\bigoplus_{C\subset c,\ D\subset d} f_C L_{cd} f_D.
\end{equation} In the rational frame these
are the slots for the same reduced support with ranks \(r_v/t_C\).
The reduced trace restricts to the reduced trace of the smaller
matrix algebra on a first corner. The restricted form is integral.
On a cyclic slot the mutually inverse decompositions are
\begin{equation}\label{eq:undo}
x\longmapsto\bigl(u^C_{1i}x u^D_{j1}\bigr)_{C,i,D,j},
 \qquad (x^{CD}_{ij})\longmapsto
              \sum_{C,i,D,j}u^C_{i1}x^{CD}_{ij}u^D_{1j}.
\end{equation}
The unit identities prove inversion. Balancing leaves precisely
the contractions with matching indices. The \(f_C\) act integrally
on the smaller lattices, so the repetition there is legal.
By the diagonal-entry test of Lemma~\ref{lem:blocks}, characteristic
projectors are integral on the smaller and larger lattices
simultaneously. Their actual atom partitions therefore coincide.
If global blocks split at a completion, use the same \(t_C\) on
every local part of \(C\). The local rational calculation uses the
corresponding local division factors and capacities.
\end{proof}

\subsection{Multiplicities at one place}

For a finite free \(\Z_p\)-algebra \(B\), the ideal \(pB\) lies in
\(\Jac B\) by geometric series, and \(\Jac B/pB\) is nilpotent.
Thus radical powers give the \(p\)-adic topology. Idempotents in
every matrix ring lift modulo the radical by the iteration used in
Section~\ref{sec:intrinsic} and completeness. In particular \(B\)
is semiperfect. Write
\begin{equation}\label{eq:localtop}
B/\Jac B=\prod_i\Mat_{n_i}(k_i)
\end{equation}
with finite fields \(k_i\). The top of a right projective \(P\)
means \(P/P\Jac B\).

\begin{lemma}\label{lem:local}
The top identifies the monoid of finite projectives up to
isomorphism with the nonnegative multiplicity vectors indexed
by the factors in \eqref{eq:localtop}. The regular module has
vector \((n_i)_i\). A complete system of size \(s\) exists exactly
when \(s\mid n_i\) for all \(i\), and all systems of fixed size
are conjugate under \(B^\times\).
\end{lemma}

\begin{proof}
Lift primitive idempotents of the semisimple quotient and take
sums to realize every vector. An isomorphism on tops lifts by
projectivity. It is onto by Nakayama, splits, and has kernel with
zero top. Nakayama again makes the kernel zero. The regular vector
follows from the row decomposition of each matrix ring. These are
the relevant Krull--Schmidt multiplicities \cite[\S4]{Krause}.

A system of matrix units in \(\End_B(B_B)=B\) is a decomposition
of the regular module into \(s\) isomorphic summands with
specified identifications. Existence follows exactly from
divisibility of the vector. Two first summands have the same vector.
An isomorphism between them transports through the two systems
to a unit conjugating those systems.
\end{proof}

For a finite-dimensional algebra over a field the same argument
uses its nilpotent radical. More generally, quotient by a nilpotent
ideal gives a bijection on isomorphism classes of finite projectives
and preserves sums. Existence follows by lifting matrix idempotents.
Mutually inverse maps on the reductions lift by projectivity,
and both composites are invertible since powers of their errors
have image in successive powers of the ideal. Consequently
\(\Lambda_C\) and \(R_C\) have identical projective multiplicities
after localization and isomorphic \(K_0\) groups. The kernel of the
rational radical projection can be strictly smaller than the
Jacobson radical at a finite place.

\begin{corollary}[Local cancellation]\label{cor:local}
Over \(\Q\) and over \(\Z_p\), a comparison of two repetitions with
the same multiplicities on matched blocks restricts, after adjoint
corrections, to a comparison with the same outer label before repetition.
\end{corollary}
\begin{proof}
First align the lifts of the matched blocks. In each block
Lemma~\ref{lem:local} or its field version conjugates the transported
copy units to the standard ones. These corrections preserve the
outer label and commute across colours. Restrict to the first
corners in \eqref{eq:undo}. Conversely a corrected comparison
can be repeated.
\end{proof}

\subsection{A genus attached to one tensor}

A marked genus datum \(\theta\) consists of the marked rational
network, with ranks, and a marked orbit of integral lattices at
every finite prime. These orbits are standard almost everywhere,
meaning the orbits of a fixed rational array of integral lattices
away from finitely many primes. The choice of that array does not
matter since any two full rational lattices agree almost everywhere.
The blocks are determined by this datum. Indeed membership of any
rational characteristic idempotent in the integral semisimple image
is tested at every prime and is invariant under marked local maps.

\begin{proposition}[Primitive marked genus]\label{prop:minimum}
Formula \eqref{eq:scale} gives the largest profile admitting matrix
units simultaneously over \(\Q\) and over each \(\Z_p\).
There is a unique marked genus datum \(\Theta(T)\) with the
smaller ranks of Theorem~\ref{thm:main} whose repetition by
\(\aaA(T)\) is the datum of \(T\). It has the same blocks and
satisfies
\begin{equation}\label{eq:scaling}
a_C(\Theta(T))=1,\qquad
 a_C(T^\mm)=m_Ca_C(T),\qquad \Theta(T^\mm)=\Theta(T).
\end{equation}
Every such datum is realized by a global integral lattice triple.
\end{proposition}

\begin{proof}
Apply Lemmas~\ref{lem:corners} and~\ref{lem:local} to the block
corners. The rational simple multiplicities in a block are the
\(r_v\), so their gcd gives the rational maximum. Rational systems
of this maximum size are integral away from the finitely many
primes in their denominators. At those primes the local semisimple residue multiplicities
are already divisible by the rational gcd. This proves both
the maximum assertion and the finite bad set.

Fix rational systems of the sizes \(a_C(T)\). At every prime
choose integral systems of these sizes, using the rational ones
where integral. Over \(\Q_p\) they are conjugate to the prescribed
rational systems by balanced units in the block corners.
Use those conjugations to view the local first corners inside
the one smaller rational network. They are standard almost
everywhere. Conjugacy of the integral systems and restriction
of the corrected comparisons to the first corners show that each
marked local orbit is independent of the choices. Conversely any
candidate for the smaller marked genus must give these orbits,
by Corollary~\ref{cor:local}.

Choose one representative triple in each joint local orbit,
standard away from finitely many primes. For each of the three
sites intersect its restricted product with its rational space. To see that this recovers the prescribed localizations,
bound all local choices between one reference lattice multiplied
and divided by a common integer. In the finite quotient between
these bounds the separate primary subgroups combine by the Chinese
remainder theorem. Trilinearity is integral since its rational
values are integral everywhere finite. This patches any consistent
genus datum.

The local comparison of the two block partitions in
Lemma~\ref{lem:corners} reflects integrality of the global
characteristic projectors by testing all primes. Hence the smaller
genus has exactly the old blocks. Lemma~\ref{lem:blocks} and
\(\Jac\Mat_m(B)=\Mat_m(\Jac B)\) show that all multiplicities
in \eqref{eq:scale} are multiplied by \(m_C\). The equality of
scales forces scale one after taking the prescribed corners.
Flattening the old corner and new copy units proves reproduction
of the same minimum under repetition.
\end{proof}

We call a datum of scale one a \emph{primitive marked genus}.
The scales here compare rational and local data jointly. Separate
maxima at individual places need not have a common rational
realization. If \(P\) is any representative of such a genus
\(\Theta\), write \(\Theta^\kk\) for the marked genus of \(P^\kk\).
The proposition identifies all marked genera with minimum \(\Theta\)
as exactly these levels, one for each positive profile \(\kk\).
Two original genera have the same minimum, with a fixed rational
identification of labels, precisely when their members can be
repeated into a common marked genus. For the converse direction
one repeats to any componentwise common multiple of the two scales.

\section{Arithmetic holonomy and stable classification}\label{sec:holonomy}

\subsection{The scalar character}

For a fixed rational network let \(G^\#\) denote its marked tensor
automorphisms and \(U\) the subgroup generated by the balanced
adjoint units. We use their groups of rational points, local points
and finite adelic points, the latter with subscript \(f\).
Write \(\T_0,\T_f\) as in Theorem~\ref{thm:main}. The groups
include the homomorphisms from the torsion part of \(H_1\), so the
character functor need not be a connected torus.

\begin{lemma}\label{lem:char}
The scalar character gives surjections
\begin{equation}\label{eq:p11-display-18}
\chi:G^\#(\Q)\longrightarrow\T_0,\qquad
 \chi:G_f^\#\longrightarrow\T_f
\end{equation}
with kernels the corresponding balanced unit images \(U(\Q),U_f\).
The characters are natural for outer labels. The kernel of the
map from the product of the three adjoint unit groups to \(U\)
is the common central scalar group, one scalar per component.
\end{lemma}

\begin{proof}
This is the character calculation of \cite[Theorem~2.3]{P10}.
First align lifts of the vertex projectors by radical units.
A marked automorphism then induces an inner automorphism on every
diagonal simple matrix algebra. Correct these by the corresponding
vertex units. Each remaining edge map commutes with the two
endpoint matrix algebras and is consequently a central scalar.
Indeed the matrix units reduce this assertion to a bimodule
endomorphism of the division algebra. The scalars satisfy
\(\lambda_{ij}\lambda_{jk}\lambda_{ki}=1\) on triangles.

If a product of balanced units acts by edge scalars, each factor
commutes with its own diagonal algebra and projectors, because the
other factors already do. Thus the producing factors are central
vertex scalars, giving precisely a coboundary. Their action is
trivial exactly when the vertex scalars agree along all edges.
It follows that the quotient is the first cohomology of each
component with its central multiplicative coefficients. This is
\(\Hom(H_1,-)\) since \(H_0\) is free. A spanning tree in each
component gives a multiplicative section by making the edge values
one on the tree. These descriptions are compatible with local splitting. Outside
a finite set the coefficients split over their local centres and
all edges are standard matrix lattices over the local integer rings.
An integral marked automorphism then aligns integral vertex
projectors by integral radical units. Its centre-preserving action
on each full matrix order has an integral invertible implementer.
Indeed the image of the column lattice under a rational implementer
is stable under every matrix unit, hence is a common fractional
ideal times the standard lattice. The local base is a discrete
valuation ring, so one scalar corrects the implementer. The
remaining edge scalars and tree corrections are units.
Thus local balanced lifts assemble adelically, with the restricted
product on the free character coordinates. A change of forest alters the
cocycle by a vertex coboundary. Relabeling acts on the homology
and the centres, proving naturality.
\end{proof}

\subsection{An intrinsic torsor}

For a marked genus datum \(\theta\) at its given ranks let
\(\cL_\theta\) be the restricted product of the specified marked
local lattice orbits. It is a transitive \(G_f^\#\)-set. Given
two tuples, choose comparisons at the finitely many places of
difference and the identity elsewhere. Choose any
\(\widehat L\in\cL_\theta\), let \(K_\theta\) be its simultaneous
stabilizer, and put
\begin{equation}\label{eq:torsor}
\cP_\theta=\chi^{-1}(\T_0)\backslash\cL_\theta,\qquad
 \cH_\theta=\T_f/(\T_0\chi(K_\theta)).
\end{equation}
Rational surjectivity gives
\(\chi^{-1}(\T_0)=G^\#(\Q)U_f\). These definitions involve a
single rational network and its local lattice orbits.

\begin{proposition}\label{prop:torsor}
The set \(\cP_\theta\) is canonically a torsor under the finite
abelian group \(\cH_\theta\). Every point is the class of the
completions of an integral model. For each legal profile \(\mm\),
\begin{equation}\label{eq:holmap}
\chi(K_{\theta^\mm})=\chi(K_\theta),\qquad
 A_{\mm,\theta}:\cP_\theta\xrightarrow{\ \sim\ }\cP_{\theta^\mm}
\end{equation}
where the map is induced by repeating a patched representative.
It preserves differences, composes under multiplication of profiles,
and commutes with outer labels acting on the profiles.
\end{proposition}

\begin{proof}
The character images of the stabilizers are unchanged by
conjugacy since \(\T_f\) is abelian. If \(g\) carries one tuple
to a second, the class of \(\chi(g)\) in \(\cH_\theta\) is
independent of the transporter. It is zero exactly when the two
tuples have the same image in \(\cP_\theta\). Surjectivity of
\(\chi\) gives a simply transitive action. Patching was proved
in Proposition~\ref{prop:minimum}.

In tree coordinates the stabilizer contains the values of the
character section on sufficiently small open congruence subgroups,
with full character units at good primes. Smith decomposition of
\(H_1\) reduces finiteness to two cases. A free generator gives a
finite idele class quotient modulo rational points and an open
congruence level, finite by the ordinary ideal class theorem and
the finite residue groups. A finite cyclic summand gives a compact
product of finite groups of roots of unity, with finite quotient by
any open subgroup. Taking a product of small enough subgroups
also handles an arbitrary coupled level.

To prove the first assertion of \eqref{eq:holmap}, take an
amplified stabilizer element at a finite place. Bring its
transported block projectors back to the chosen ones by integral
radical units, then its complete copy systems back by integral
adjoint units as in Corollary~\ref{cor:local}. These corrections
have trivial character. The adjusted element restricts to a
first-corner stabilizer with the same character. To see the last
point, choose a rational frame aligning the block projectors.
The tree section commutes with the standard copy units and acts
by the same edge scalar on every copy. After removing it, each
balanced factor centralizes its own copy units and restricts to
a balanced unit downstairs. Conversely, a stabilizer downstairs
can be corrected to align the block lifts and then repeated,
preserving its character. Integral corrections assemble at the
finite adeles. This proves equality of the images.

For the map on torsors choose two patched representatives and
align their integral block projectors by rational changes of frame.
The latter change character differences at most by \(\T_0\).
Correct an adelic comparison at the target by integral radical
units to make it preserve the block projectors. The repeated
comparison has the same character, by the argument just given.
Thus repetition preserves differences in the common group in
\eqref{eq:holmap}. This proves well-definedness on the two torsors
and bijectivity. Flattening copies proves composition on actual
representatives. A rational lift of an outer label between two
data acts by transport of lattice tuples. Two lifts differ by a
rational marked automorphism, hence induce the same map on
\eqref{eq:torsor}. Naturality follows by matching the block
projectors before repeating.
\end{proof}

In coordinates relative to chosen representatives the transports
are affine. For example, if a lift \(s\) of a label \(\sigma\)
satisfies \(s\widehat L=u\widehat L'\), its map on these coordinates
is \(h\mapsto \sigma_*h+[\chi(u)]\). Replacing the lift or the
transporter has no effect. Composition follows by transporting
the same actual tuple in two steps.

\subsection{The arithmetic input}

Let \(R\) be a full order in a semisimple rational algebra \(A\)
with centre \(Z\), and put \(\widehat R=\prod_p R_p\) and
\(A_f=A\otimes_\Q\Af\). Define
\begin{equation}\label{eq:normgroup}
\begin{aligned}
 B(R)&=\frac{(Z\otimes_\Q\Af)^\times}{\nrd(A^\times)\nrd(\widehat R^\times)},\\
 X(R)&=A^\times\backslash A_f^\times/\widehat R^\times .
\end{aligned}
\end{equation}
Write \(\nu:X(R)\to B(R)\) for reduced norm. For the block
order \(R_C\) we use \(B_C,X_C,\nu_C\).
We record the precise classical result needed below
\cite[Theorems~2 and 12, Lemmas~5 and 8, (4.1)--(4.2) and (5.1)]{Yu}.

\begin{lemma}[Norm classes]\label{lem:norm}
The class set \(X(R)\) is finite and \(\nu\) is onto. For \(q\ge2\)
reduced norm induces a bijection
\begin{equation}\label{eq:stable-norm}
\GL_q(A)\backslash\GL_q(A_f)/\GL_q(\widehat R)
                  \xrightarrow{\ \sim\ }B(R).
\end{equation}
In particular \(B(\Mat_q(R))=B(R)\) for all \(q\ge1\).
\end{lemma}

\begin{proof}
The class set is the set of locally free rank-one right
\(R\)-lattices, by patching \(g\widehat R\) in \(A\).
Finiteness is the classical finiteness theorem for order genera
\cite{Jacobinski,Yu}. Finite-place reduced norms are onto, with
unit lifts at almost all places. The rational image is the subgroup
positive at each ramified real place of the corresponding centre,
by the Hasse--Schilling--Maass theorem. It is independent of matrix
size.

For the integral norm image use the following elementary property
of a semilocal ring. A right unimodular row can make its first entry
invertible by adding right multiples of the other entries. Modulo
the radical, in each simple matrix factor the images of all entries
together span the target. Choose a complement to the image of
the first operator inside the sum of the other images. Map its kernel isomorphically to that
complement by a linear combination of the remaining maps on
the right, taking that correction to be zero on a complement
of the kernel. The coefficients lift since invertibility lifts.
Clearing rows and columns now expresses any invertible matrix
as a product of elementary matrices and diagonal units.
Elementary matrices have reduced norm one. This proves
\(\nrd\GL_q(R_p)=\nrd R_p^\times\) at every prime.

For \(q\ge2\) the norm-one groups of the simple factors of
\(\Mat_q(A)\) are simply connected with a noncompact
archimedean factor in each case. Strong approximation away from
infinity gives density of rational norm-one points in the finite
adelic norm-one group. For two representatives of the same norm
class use a rational and an integral factor to make their norms
equal. Their quotient then has norm one. Approximate it by a
rational norm-one element in its coset for the conjugate of the
open integral level. This gives equality of double cosets.
\end{proof}

A totally definite quaternion division algebra at matrix size one
need not have this injectivity. We use \(X(R)\) at that size,
including all its fibres over \(B(R)\), cf.\ \cite{SmertnigVoight}.

\begin{proposition}[Separation at a fixed genus]\label{prop:separation}
Let \(P,Q\) have the same marked datum \(\theta\). Choose \(q\ge2\)
divisible by the exponents of every \(B_C\) for \(P\).
They have the same point in \(\cP_\theta\) if and only if uniform
repetition by \(q\) makes them marked integrally isomorphic.
\end{proposition}

\begin{proof}
Equality gives an adelic comparison with character in \(\T_0\).
Apply a rational lift of its inverse character to the second model.
The comparison is now a product of balanced units. Align the
integral block projectors in rational frames by radical units
and correct the comparison at each prime by integral radical units.
Its semisimple entries are \(g_C\in(A_C\otimes\Af)^\times\).
After repetition the norm classes are \(q[\nrd g_C]=0\).
By Lemma~\ref{lem:norm} each repeated entry is a rational
factor times an integral unit of the amplified order.

Lift the two factors through the rational and integral radical
kernels. Units lift modulo a nilpotent ideal by lifting an inverse
and correcting the two products by finite geometric series.
In the aligned rational frame let \(g\) be the repeated comparison,
and let \(a\) and \(k\) be the lifted rational and source-stabilizing
factors. Then \(r=a^{-1}gk^{-1}\) lies in the finite adelic radical
group \(U_f=\prod_c(1+J_c^\mathrm{new}\otimes\Af)\) of the
repeated adjoints, where \(J_c^\mathrm{new}\) is the rational
radical at the new ranks. Rational radical units are dense by additive
approximation in each radical space and \(j\mapsto 1+j\).
If \(K_{\mathrm{src}}\) is the open stabilizer of the three completed
source lattices in this frame, choose a rational radical unit in
\(r(K_{\mathrm{src}}\cap U_f)\). Replacing \(r\) by it gives a
rational comparison taking the same source lattices to the
same target lattices. (In the opposite frame use the conjugate
open stabilizer.) Intersecting with the rational spaces proves
integral isomorphism. The reverse follows from \eqref{eq:holmap}.
\end{proof}

\subsection{The category of minimum data}

Let \(\cG\) have as objects the primitive marked genera of
Proposition~\ref{prop:minimum}. Its arrows are the rational outer
labels preserving the minimum ranks and carrying the specified
marked local orbits to one another at every prime. In particular
the label matches the integral blocks. Composition and inverses
are those on the support and its component centres. There are
finitely many arrows between any two objects, although the whole
groupoid can have infinitely many objects. Proposition~\ref{prop:torsor}
defines a functor \(\Theta\mapsto\cP_\Theta\) with its specified
transports.

For \(T\) at scale \(\kk=\aaA(T)\) define
\begin{equation}\label{eq:eta}
\eta_T=A_{\kk,\Theta(T)}^{-1}([\widehat T]),\qquad
 \cS(T)=(\Theta(T),\eta_T).
\end{equation}
An isomorphism of such pairs is an arrow \(\sigma\) of \(\cG\)
satisfying \(\cP(\sigma)(\eta_T)=\eta_{T'}\).
In particular it is the whole marked local orbit datum, together
with the rational label, that specifies the affine map.

There is a direct way to compute the point. Fix once and for all the rational matrix units of maximal common size
as in Proposition~\ref{prop:minimum}. At every finite prime where
these are already integral, take those same units and the identity
alignment. At the remaining finitely many primes align integral
systems to them using balanced adjoint units. Equivalently, only a
restricted adelic family of balanced alignment units may be used;
arbitrary independent local corrections need not be adelic.
Different integral systems
are conjugate integrally, and two such alignments of the same
systems differ by balanced units centralizing the copy units.
These restrict to balanced units on the first corners. The
resulting adelic corner thus defines a point in \eqref{eq:torsor}.
Repeating it uses only corrections of trivial character, up to a
rational change of frame. The point is \eqref{eq:eta}. Arbitrary
additional local character changes are permissible for identifying
the genus alone and may move this point.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:transitive} proves the equivalence relation.
The first assertion is Proposition~\ref{prop:minimum}. The second
follows from Proposition~\ref{prop:torsor} and \eqref{eq:eta}.
An integral comparison at any two legal amplifications induces
an arrow on the minimum data by \eqref{eq:scaling}. Its action
on the points is forced by the composition and transport laws of
\eqref{eq:holmap}.

Conversely use an arrow of pairs to identify the two minimum data.
In the resulting marking put
\begin{equation}\label{eq:p11-display-24}
\ell_C=\lcm(a_C(T),a_C(T')).
\end{equation}
Repeat the two models by the quotient profiles
\(\ell_C/a_C(T)\) and \(\ell_C/a_C(T')\). They now belong to
the same marked genus, with equal torsor points. By
Proposition~\ref{prop:separation} a further uniform \(q\) makes
them integrally isomorphic. Its exponents may be computed at the
minimum level by Lemma~\ref{lem:norm}. This proves \eqref{eq:main}.
\end{proof}

Consequently the unmarked stable classes over the isomorphism
type of \(\Theta\) are the orbits of
\(\Aut_{\cG}(\Theta)\) on \(\cP_\Theta\).
Any set-valued invariant of integral isomorphism classes unchanged
by all legal repetitions factors uniquely through the isomorphism
classes of \eqref{eq:eta}. Indeed such an invariant is constant on
the left side of \eqref{eq:main}, and every datum and point on the
right is realized. This is an assertion about invariants of objects.
The finite outer action alone does not determine their arithmetic
automorphism groups.

\section{Integral roots and the regular class}\label{sec:roots}

\subsection{Realizing projective classes}

We give the ring-theoretic details so that the passage from a
class in a Grothendieck group to an actual integral matrix system
is explicit. Let \(\Lambda\) be a nonzero unital ring finite free
over \(\Z\), \(A=\Lambda\otimes\Q\), with right modules understood.
We allow a rational radical. The nilpotent quotient
\(\overline\Lambda=\Lambda/(\Lambda\cap\rad A)\) preserves
the projective monoid, \(K_0\) and all local \(K_0\)'s by the
lifting argument after Lemma~\ref{lem:local}.

A \(\Lambda\)-lattice projective at every finite completion is
projective. Indeed split a free presentation \(\Lambda^N\to P\)
by asking that the identity of \(P\) lie in the image of
\(\Hom_\Lambda(P,\Lambda^N)\to\End_\Lambda(P)\).
The Hom groups commute with completion by finite presentation
and flatness. The obstruction in the cokernel is a class in a
finitely generated abelian group, zero in every completion and
hence zero. If \(P\) generates locally at every completion, it
also generates globally. Its trace ideal
\(\sum_{\phi:P\to\Lambda}\phi(P)\) is the unit ideal by the same
local test. A finite sum of copies of \(P\) then surjects onto
\(\Lambda\), and the surjection splits. We call a finite projective
generator a progenerator.

\begin{lemma}\label{lem:realization}
There are natural identifications
\begin{equation}\label{eq:classkernel}
\Cl(\Lambda)=\tors K_0(\Lambda)
        \simeq B(\overline\Lambda).
\end{equation}
Every element of \(\Cl(\Lambda)\) is \([I]-[\Lambda]\) for a
locally free rank-one right lattice \(I\). If \(P_0\) is a
progenerator, every class in \([P_0]+\Cl(\Lambda)\) has a
projective representative with the same local isomorphism types
as \(P_0\).
\end{lemma}

\begin{proof}
First take \(A\) semisimple. For a class \([P]-[Q]\) in the
local kernel add a projective complement of \(Q\) to both terms
to obtain \([M]-[\Lambda^s]\), where \(s\ge1\).
Equality locally in \(K_0\) gives \(M_p\simeq\Lambda_p^s\)
by Lemma~\ref{lem:local}. Also \(M_\Q\simeq A^s\).
For example, an invertible module map exists over \(\Q_p\),
so the determinant polynomial on the rational Hom space is
nonzero and has a nonzero value over \(\Q\).
If \(s\ge2\), choose a rank-one lattice \(I\) with the same norm
class as \(M\). Lemma~\ref{lem:norm} gives
\(M\simeq I\oplus\Lambda^{s-1}\). For \(s=1\) take \(I=M\).

Equality of two such classes permits addition of the same
projective and then a free complement, hence a common free
stabilization. Block sum multiplies reduced norms. Conversely
equal norm classes give an isomorphism after adding free
summands by \eqref{eq:stable-norm}. This proves the group
identification. Its finiteness and torsion freeness of local
\(K_0\) give \eqref{eq:classkernel}. In the general case lift
projective representatives from \(\overline\Lambda\).
Local isomorphism to the regular module lifts as well.

Finally pass by Morita equivalence to
\(S=\End_\Lambda(P_0)\), taking \(P_0\) to \(S_S\).
The equivalence commutes with completions and identifies the
two local kernels. Pulling a rank-one representative over \(S\)
back to \(\Lambda\) proves the last assertion.
\end{proof}

\begin{lemma}\label{lem:free}
A stably free right \(\Lambda\)-module of rank at least two is free.
\end{lemma}

\begin{proof}
This is the stable range used in Bass cancellation \cite{Bass}.
For a direct argument consider a right unimodular row
\((b_1,\ldots,b_n)\) with \(n\ge3\).
Over the semilocal algebra \(A\) the first entry can be made
invertible by adding right multiples of the others, as in
Lemma~\ref{lem:norm}. The determinant of left multiplication by
\(b_1+\sum_{i>1}b_i x_i\) is therefore a nonzero polynomial
in the rational coordinates of the \(x_i\). Integral choices are
Zariski dense, so elementary column operations over \(\Lambda\)
make \(b_1\) invertible over \(A\). Then \(b_1\Lambda\) contains
\(N\Lambda\) for some integer \(N>1\).

The finite ring \(\Lambda/N\Lambda\) is semilocal. Make the
second entry a unit modulo \(N\Lambda\) by adding multiples
of the other entries, and lift these operations. Now
\(b_1\Lambda+b_2\Lambda=\Lambda\). Use the first two entries
to clear all the others, then to make the third entry one.
Clear the first two and permute. Thus the kernel of every
split surjection \(\Lambda^n\to\Lambda\) is free for \(n\ge3\).
From \(Q\oplus\Lambda^s\simeq\Lambda^{t+s}\), \(t\ge2\),
cancel the last free summand at each step using its projection.
\end{proof}

\begin{proposition}[Dividing the regular module]\label{prop:regular}
For a positive integer \(t\) the following are equivalent.
\begin{enumerate}
\item The ring \(\Lambda\) contains a complete system of size \(t\).
\item There is a finite projective \(P\) with
\(P^{\oplus t}\simeq\Lambda_\Lambda\).
\item The regular class \([\Lambda]\) belongs to \(tK_0(\Lambda)\).
\end{enumerate}
For \(t\ge2\) every solution of \(t x=[\Lambda]\) has a projective
representative, and every projective representing that solution
satisfies the second assertion.
\end{proposition}

\begin{proof}
The first equivalence is the standard matrix-unit criterion for endomorphism rings (see \cite[Lemma~2.1]{LevyRobsonStafford}). It follows from the decomposition of the regular module by the matrix units. The second assertion implies the third.
Assume \(t x=[\Lambda]\) and \(t\ge2\).
Base change to \(\Q\) and every \(\Z_p\) shows that all rational
and local multiplicities of the regular module are divisible by
\(t\). Take first summands of the corresponding systems.
The local summands become isomorphic to the rational summand
over \(\Q_p\) by cancellation over a finite-dimensional algebra.
Outside finitely many primes use the rational units themselves.
Patch the local summands in this rational module to a lattice
\(P_0\). It is a progenerator by the local tests above, since each
local regular module is a sum of \(t\) copies.

The local projective groups are torsion-free, so
\(x-[P_0]\in\Cl(\Lambda)\). Lemma~\ref{lem:realization}
supplies a projective \(P\) of class \(x\). Any such \(P\) has
the same local multiplicity vectors and is a progenerator.
Apply Morita equivalence again, this time using \(P\) itself.
For \(S=\End_\Lambda(P)\) one has
\begin{equation}\label{eq:p11-display-26}
[\Hom_\Lambda(P,\Lambda)]=t[S]\quad\text{in }K_0(S).
\end{equation}
The module on the left is stably free by adding a common projective
and its complement. The ring \(S\) is finite free over \(\Z\).
Lemma~\ref{lem:free} makes this module free of rank \(t\), and
the inverse equivalence gives \(\Lambda\simeq P^{\oplus t}\).
Existence for \(t=1\) is automatic. For that size an arbitrary
projective of the same class as \(\Lambda\) need not be isomorphic
to the regular module.
\end{proof}

\subsection{The global obstruction}

Apply Proposition~\ref{prop:regular} to \(\Lambda=\Lambda_C\).
Write \(a=a_C(T)\) and \(B=\Cl(\Lambda)\).
By the local and rational summand construction in that proof
there is a progenerator \(P_0\) whose \(a\)-fold sum is locally
the regular module everywhere. Set
\begin{equation}\label{eq:beta}
\beta_C(T)=[\Lambda]-a[P_0]\pmod{aB}\ \in B/aB.
\end{equation}
The local multiplicities of \(P_0\) are forced. All choices
therefore differ in \(K_0\) by members of \(B\).
Conjugation of the lifted block projectors identifies their orders
up to inner automorphism, which acts trivially on projective
classes. Thus \eqref{eq:beta} is intrinsic, with its natural
transport under block identifications.
In \(K_0(\Lambda)/B\) the regular class has largest divisibility
\(a\), since \(P_0\) realizes the division and the rational and
local multiplicities bound every division.

\begin{proof}[Proof of the exact division assertions of
Theorem~\ref{thm:roots-intro}]
By Lemma~\ref{lem:corners} and Proposition~\ref{prop:regular}
we must solve \(t x=[\Lambda]\) independently in each block.
First \(t\mid a\) by the multiplicities. For such \(t\), the class
\(x-(a/t)[P_0]\) must belong to \(B\), by local torsion freeness.
Thus a solution exists exactly when
\([\Lambda]-a[P_0]\in tB\). This is precisely the stated
condition on \(\beta_C(T)\).

For any abelian group \(G\) one has
\begin{equation}\label{eq:lcm}
mG\cap nG=\lcm(m,n)G.
\end{equation}
Indeed write \(m=du,\ n=dv\), with \(ru+sv=1\).
For \(x=my=nz\) we have \(x=duv(rz+sy)\).
The reverse inclusion is immediate. The removable factors are
bounded by \(a\), closed under divisors and closed under least
common multiples. They are exactly the divisors of one largest
integer \(d_C\). The factor \(d=(d_C)_C\) is realized
simultaneously by the orthogonal block systems and commutation
between colours. Every root of profile \(d\) is primitive, since
further division would contradict maximality.
The full interval assertion will follow in
Section~\ref{app:interval}.
\end{proof}

\begin{proposition}[Least repetition for full division]\label{prop:least}
At a block with scale \(a\) and \(g\in B\) representing
\(\beta_C(T)\), a repetition by \(m\) has obstruction \(mg\)
modulo \(maB\) under the matrix Morita identification. The new
scale \(ma\) can be removed exactly when
\begin{equation}\label{eq:least}
g\in aB+B[m],
 \qquad B[m]=\{b\in B:mb=0\}.
\end{equation}
There is a least such \(m\), dividing all the others. It equals
the least order of a representative of \(g+aB\).
\end{proposition}

\begin{proof}
Under Morita equivalence the repeated regular class goes to
\(m[\Lambda]\), while a local root of size \(ma\) can be taken
to \(P_0\). Thus the condition is \(mg\in maB\), equivalent to
\eqref{eq:least}. Decompose \(B\) into cyclic groups of prime
power order. On a coordinate of order \(\ell^s\) write
\(c=\min(v_\ell(a),s)\), \(h=\min(v_\ell(g),s)\), using
\(v_\ell(0)=+\infty\) and an integer representative of the coordinate.
If \(h\ge c\) the coset contains zero there. Otherwise every
representative has the same valuation \(h\), forcing
\(\ell^{s-h}\mid m\). Choosing the zero coordinate wherever possible
attains the least common multiple of the remaining requirements.
\end{proof}

\subsection{Which roots are isomorphic?}

For an allowed profile \(\ta\) put
\begin{equation}\label{eq:p11-display-30}
\mathcal R_C(t_C)=\{[P]_{\simeq}: P^{\oplus t_C}
                                  \simeq(\Lambda_C)_{\Lambda_C}\}.
\end{equation}
Here and below \(\mathcal R_C\) denotes a set of actual module
isomorphism classes. At \(t_C=1\) it is a singleton. For \(t_C>1\)
its image in \(K_0\) is the entire solution set of
\(t_C x=[\Lambda_C]\), by Proposition~\ref{prop:regular}.
When nonempty that image is a torsor for
\(\Cl(\Lambda_C)[t_C]\). Distinct modules can give the same point
of the image.

\begin{proposition}\label{prop:root-orbit}
Use the marking transported from \(T\), so that the repeated
root admits a marked comparison with \(T\). The marked classes
of roots of profile \(\ta\), with the comparison itself forgotten,
are in bijection with
\begin{equation}\label{eq:actualorbit}
\Aut^\#_{\Z}(T)\backslash\prod_C\mathcal R_C(t_C).
\end{equation}
\end{proposition}

\begin{proof}
A marked automorphism carries the block projectors to other lifts.
Realign them by an integral radical unit. Two realignments differ
by a unit commuting with the projectors and hence induce inner
automorphisms on the corner rings. This gives an action on the
indicated module classes, compatible with composition.
Complete systems in each corner up to conjugation by its units
are precisely the possible first-summand classes. The conjugations
are realized by balanced automorphisms. An identification of two
systems restricts to an isomorphism of their first corners.
Conversely a marked isomorphism of first corners can be corrected
to align the block projectors and then repeated so as to intertwine
the specified systems. Composing with the decompositions
\eqref{eq:undo} gives an automorphism of the target.
\end{proof}

For unmarked roots a label at the smaller ranks might permute
blocks with unequal repetition numbers and need not extend to an
automorphism of the fixed target. The unmarked test below uses
the labels of the smaller models.

\section{Integral representatives and cancellation}\label{sec:fibres}

\subsection{The finite configuration at all levels}

We describe the additional data required to recover ordinary classes
over \eqref{eq:eta}. Fix a marked minimum datum \(\Theta\) and
a representative \(P\). Choose rational frames aligning the
integral block lifts and a spanning forest for the scalar characters.
Use \(A_C,R_C,X_C,B_C\) at this minimum level.
A covering group of the marked comparisons is
\begin{equation}\label{eq:p11-display-32}
\widetilde G=\left(\prod_c S_c^\times\right)\rtimes\T ,
 \qquad
 \overline G=\left(\prod_C A_C^\times\right)\times\T
\end{equation}
after projecting away the adjoint radicals. The forest section
commutes with the diagonal vertex algebras, so the character action
on the quotient is trivial. The kernel acting trivially on the
tensor consists of common scalar centres. The projection
\(\pi:\widetilde G\to\overline G\) has the different kernel
\(\prod_c(1+J_c)\). Let \(\widetilde K\) be the stabilizer
of \(\widehat P\) in \(\widetilde G_f\), and put
\begin{equation}\label{eq:p11-display-33}
\overline K=\pi(\widetilde K),\qquad
 U_C=\widehat R_C^\times,\qquad
 W=\{u\in\T_f:(1,u)\in\overline K\},\qquad
 H_{\aux}=\T_f/(\T_0 W).
\end{equation}
The group \(H_{\aux}\) is finite by the congruence argument of
Proposition~\ref{prop:torsor}. The quotient by the full character
image will generally be smaller.

\begin{proposition}[Finite levels, after \cite{P10}]\label{prop:configuration}
There is a finite group \(\Omega\) acting on
\(H_{\aux}\times\prod_C X_C\), by translations \(\delta_H\)
on the first coordinate and permutations inducing translations
\(\delta_C\) on norms. Write
\begin{equation}\label{eq:p11-display-34}
Y_C(1)=X_C,\quad Y_C(k_C)=B_C\ (k_C>1),\qquad
 \nu_C^{(1)}=\nu_C,\quad \nu_C^{(k_C)}=\id\ (k_C>1).
\end{equation}
Then the full marked genus at level \(\kk\) is
\begin{equation}\label{eq:yk}
\mathcal Y_\kk=
 \left(H_{\aux}\times\prod_C Y_C(k_C)\right)/\Omega .
\end{equation}
The first and untouched coordinates keep their actions.
At \(k_C>1\) the translation is \(k_C\delta_C\).
Repetition by \(\mm\) preserves the first coordinate and on the remaining coordinates acts by
\begin{equation}\label{eq:p11-repeat-map}
x_C\longmapsto\begin{cases}x_C,&m_C=1,\\ m_C\nu_C^{(k_C)}(x_C),&m_C>1.\end{cases}
\end{equation}
The stable point in the coordinates of \(P\) is the image of
the first coordinate in \(H_{\aux}/\delta_H(\Omega)\).
\end{proposition}

\begin{proof}
The completion and intersection construction gives the marked class
set as
\begin{equation}\label{eq:p11-display-36}
\widetilde G(\Q)\backslash\widetilde G_f/\widetilde K
  \simeq\overline G(\Q)\backslash\overline G_f/\overline K .
\end{equation}
For the second bijection lift the rational and stabilizer factors
of a projected comparison. The remaining radical discrepancy can
be removed by rational density in the conjugate open level, as
in Proposition~\ref{prop:separation}. Surjectivity follows from the
rationally split diagonal and character sections.
The product of the \(U_C\) is contained in \(\overline K\) by
lifting units and is normal there by transport of the actual
adjoint orders. The subgroup \(W\) is central. Taking the quotient
first by \((\prod_C U_C)\times W\) gives the product of finite
class sets at level one. Let \(\Omega\) be the effective image of
the remaining right action of \(\overline K\) on that product.
The norm translations are the norm classes of its vertex entries.
A stabilizer element acting trivially has zero translations,
so these descend to the effective group.

For a level \(\kk\) let \(\rho_\kk\) repeat the vertex blocks
diagonally and keep the character. Writing \(\overline K_\kk\)
for the projected stabilizer there gives
\begin{equation}\label{eq:stab}
\overline K_\kk=
 \left(\prod_C\GL_{k_C}(\widehat R_C)\right)\rho_\kk(\overline K).
\end{equation}
Indeed the integral units on the right lift through the nilpotent
kernels. A downstairs stabilizer can be corrected by integral
radical units to respect the block lifts, then repeated. Conversely
an upstairs stabilizer has its transported systems corrected by
integral adjoint units as in Proposition~\ref{prop:torsor}.
Their projections lie in the displayed product. After this
correction the character section commutes with the copy systems.
The remaining balanced factors commute with those systems and so
are identical diagonal repetitions of the first-corner factors in
each block. This proves \eqref{eq:stab}.
Testing a diagonal entry and its inverse shows that the
pure-character subgroup at level \(\kk\) is still \(W\).

The diagonal rational section of the projected group commutes with
the chosen block lifts. Hence the model reconstructed from such
a projected representative repeats by \(\rho_\kk\), using those
same integral block projectors. The projected representative
suffices because of the radical comparison already proved.
Apply \eqref{eq:stable-norm} to every changed block. Norms of
diagonal repetitions are the indicated powers, giving both the
maps and the translated actions in \eqref{eq:yk}. Finally
\(\delta_H(\Omega)\) is precisely the image of the simultaneous
stabilizer in \(H_{\aux}\), which proves the last assertion.
\end{proof}

\subsection{Reading the integral obstruction at a finite level}

\begin{lemma}\label{lem:beta-coordinate}
For a class represented by \((h,x)\) in \eqref{eq:yk} put
\(b_C=\nu_C^{(k_C)}(x_C)\).
Under the Morita identification with the reference block,
\begin{equation}\label{eq:beta-coordinate}
\beta_C(T)= b_C \pmod{k_C B_C}.
\end{equation}
\end{lemma}

\begin{proof}
Fix a block and write \(R=R_C(P), A=A_C(P), k=k_C\).
Let \(g\in\GL_k(A\otimes\Af)\) be its vertex entry for a
projected comparison carrying \(\widehat{P^\kk}\) to the chosen
tuple. In the right-module convention with column vectors put
\begin{equation}\label{eq:p11-display-39}
M=A^k\cap g\widehat R^{\,k}.
\end{equation}
The semisimple image of the block order at \(T\) is
\(\End_R(M)\). In fact its completion is
\(g\Mat_k(\widehat R)g^{-1}\) by transport of adjoints and the
trivial character action on their semisimple quotients. This is
also the completion of the indicated endomorphism order.
The nilpotent kernel makes no difference to \(K_0\).
The module \(M\) is locally free of rank \(k\), hence a
progenerator. The Morita equivalence takes the regular module
of its endomorphism ring to \(M\) and a local root of size \(k\)
to a module locally isomorphic to \(R\). Thus \eqref{eq:beta}
becomes \([M]-k[R]\bmod k\Cl(R)\), whose class is
\([\nrd(g)]\bmod k B_C\) by Lemma~\ref{lem:realization}.
This establishes the convention in \eqref{eq:beta-coordinate}.

Changing a representative of the orbit adds \(k_C\delta_C\)
to the norm, while changing the minimum representative changes
the origin by a repeated base-level class. Changing forest
coordinates multiplies a vertex factor by a repeated central
scalar. Its norm shift is again a multiple of \(k_C\).
All these shifts vanish in \eqref{eq:beta-coordinate}.
\end{proof}

For a fixed target tuple the criterion for a factor \(t_C\mid k_C\)
can now be read as \(b_C\in t_C B_C\). To lift through a proper
factor solve \(t_C z_C=b_C\) and lift \(z_C\) through the surjective
norm map at the smaller scale. At a factor one keep the original
coordinate. Keeping \(h\) gives an actual tuple mapping to the
target. This proves sufficiency a second way, even when the
simultaneous stabilizer couples all the blocks.

\subsection{Cancellation}

Let \(\xi\in\cP_\Theta\) have a chosen lift \(h\in H_{\aux}\)
and put \(\Omega_0=\ker(\delta_H:\Omega\to H_{\aux})\).
Let \(F_\xi(\kk)\) denote the fibre of marked integral classes
above \(\xi\) at scale \(\kk\).

\begin{theorem}[Cancellation and the full fibre]\label{thm:cancel}
One has
\begin{equation}\label{eq:markedfib}
F_\xi(\kk)\simeq
                  \left(\prod_C Y_C(k_C)\right)/\Omega_0.
\end{equation}
At this scale, marked stable equivalence implies marked integral
isomorphism precisely when the displayed action is transitive.
This holds at every scale simultaneously if and only if all
\(B_C\) are trivial and \(\Omega_0\) is transitive on
\(\prod_C X_C\).

Let \(\Gamma=\Aut_{\cG}(\Theta)\) and
\(\Gamma_\xi=\Stab_\Gamma(\xi)\). The full set of ordinary unmarked
isomorphism classes above the unmarked stable class of \(\xi\) is
\begin{equation}\label{eq:unmarkedfib}
\Gamma_\xi\backslash\bigsqcup_{\kk}F_\xi(\kk).
\end{equation}
For representatives at one specified scale with this marking
and point, the residual group is \(\Gamma_{\xi,\kk}\).
\end{theorem}

\begin{proof}
Bring the first coordinate of a representative to \(h\) by
\(\Omega\). The freedom remaining is exactly \(\Omega_0\).
This proves \eqref{eq:markedfib} and the fixed-scale test.
Take every \(k_C\) equal to a common multiple at least two of
the norm exponents. All norm translations vanish, so transitivity
forces all \(B_C\) to be trivial. The unit scale then forces
transitivity on \(\prod_C X_C\). Conversely every other product
in \eqref{eq:markedfib} is an equivariant projection of that
product when all \(B_C\) are trivial.

An unmarked class over the given stable class can be marked
at \(\Theta\) with point \(\xi\) by an arrow of the groupoid.
Its residual changes of marking are exactly the elements of
\(\Gamma_\xi\). Each such label sends the scale to its transported
scale, and its rational lift at those ranks acts on the ordinary
classes. Any two lifts induce the same map by marked isomorphism.
Conversely an ordinary integral comparison between two objects
in this union identifies their actual ranks, induces the same
minimum label by \eqref{eq:scaling}, and preserves \(\xi\).
This proves \eqref{eq:unmarkedfib}.
\end{proof}

Thus two ordinary representatives of a stable point are isomorphic
exactly when they belong to the same orbit in \eqref{eq:unmarkedfib}.
If only a specified family of inputs is allowed, cancellation is
equivalent to meeting each stable fibre in at most one such orbit.
Across unrestricted scales a nonempty support always permits
models of different site dimensions. Even equality of all dimensions
will not suffice in general, as Section~\ref{sec:examples} shows.

\subsection{The ranks of primitive representatives}

\begin{theorem}[Primitive scales]\label{thm:spectrum}
In every marked stable class over \(\Theta\) there is a primitive
representative of scale \(\kk\) if and only if
\begin{equation}\label{eq:spectrum}
\prod_{\ell\mid k_C,\ \ell\ {\rm prime}}\ell\ \mid\ |B_C|
                      \qquad\text{for every }C .
\end{equation}
In particular primitive ranks are unbounded in every such class
if some \(B_C\) is nontrivial. If they are all trivial, the only
primitive scale is the minimum.
\end{theorem}

\begin{proof}
By \eqref{eq:beta-coordinate}, primitivity is equivalent to
\(b_C\notin\ell B_C\) for each prime \(\ell\mid k_C\).
Multiplication by \(\ell\) is invertible if \(\ell\nmid |B_C|\).
If all primes in question divide the group order, choose an
element outside \(\ell B_C(\ell)\) on each relevant primary
summand \(B_C(\ell)\). The choices can be made independently in
all blocks. Use them as the norm coordinates in \eqref{eq:yk}
and choose the prescribed lift \(h\) of the stable point.
All primitivity tests are invariant under the orbit action.
Arbitrarily large powers of any one allowed prime give the
unbounded assertion.
\end{proof}

The stable data therefore determine the available primitive
scales. The obstruction of a given representative tells which
roots can be extracted from that representative. Exact counts
and the interval of terminal profiles are proved in
Section~\ref{app:interval}.

\section{Projective categories and positive rays}\label{sec:categorical}

We now give a second complete description. The arithmetic and
the categorical descriptions answer different practical questions.
The former compares local types and a finite obstruction. The
latter specifies the integral algebraic structure whose equivalences
are detected by common repetitions.

\subsection{The three functors and their pairing}

For colour \(i\) let \(\cP_i=\proj\!-\!E_i\) be the additive
category of finitely generated projective right modules. It is
understood up to a small skeleton. For a block \(C\) of colour \(i\)
put
\begin{equation}\label{eq:ray}
G_C=e_C E_i,\qquad \cA_C=\add(G_C),\qquad
 \rho_C=\Q_{>0}[G_C]\ \subset K_0(\cA_C)\otimes_\Z\Q .
\end{equation}
Here \(\add\) permits finite sums and direct summands, and \(K_0\)
is the group completion for direct sum. The class has infinite
order by its positive rational rank. The choice of lift of the
block idempotent changes \(G_C\) only by an isomorphism.

Write \(P^\vee=\Hom_{E_i}(P,E_i)\) for the left dual of a
projective right \(E_i\)-module. The commuting actions make
each actual cyclic lattice \(L_{ij}\) an \(E_i\)-\(E_j\)
bimodule. Define
\begin{equation}\label{eq:functor}
U_{ij}(P,Q)=P\otimes_{E_i}L_{ij}\otimes_{E_j}Q^\vee,
 \qquad (P,Q)\in\cP_i\times\cP_j^{\op}.
\end{equation}
Each value is a direct summand of a finite sum of copies of
\(L_{ij}\), so is finite free over \(\Z\). No flatness assumption
on the lattice is involved. For projectives \(P,Q,R\) at colours
one, two and three the three resulting groups carry the pairing
\begin{equation}\label{eq:tau}
\begin{split}
 &\tau_{P,Q,R}(p\otimes x\otimes f,\ q\otimes y\otimes g,\
                                            r\otimes z\otimes h)\\
 &\hspace{35mm}=t\bigl(h(p)x,\ f(q)y,\ g(r)z\bigr).
 \end{split}
\end{equation}
For example \(h(pa)=h(p)a\) gives balancing at the first
tensor product. Moving \(b\) from \(xb\) to \(bf\) uses the
second balancing identity for \(t\), since \((bf)(q)=bf(q)\).
Cyclic rotation proves all other relations. The pairing is
dinatural in each variable. In the first variable, applying
\(u:P\to P'\) to \(p\) has exactly the same effect as replacing
\(h'\) by \(h'u\). In particular simultaneous transport by
isomorphisms and their inverses in the opposite variables
preserves the form.

Denote these data by \(\cD(T)\). An equivalence consists of
additive equivalences \(F_i:\cP_i\to\cP'_i\) carrying each block
subcategory onto a corresponding one up to isomorphism and
carrying its ray to the corresponding ray, together with natural
isomorphisms
\begin{equation}\label{eq:p11-display-46}
U_{ij}(P,Q)\ \simeq\ U'_{ij}(F_iP,F_jQ)
\end{equation}
preserving \eqref{eq:tau} on every triple. A block bijection is
allowed at each ordered colour. No preferred integral generator
on a ray is retained.

\begin{remark}\label{rem:intrinsicblocks}
The block subcategories can themselves be recovered from the
additive category. Rationalize its Hom groups and split idempotents.
This gives \(\proj\!-\!S_i\), since the rational regular object
generates after splitting. Its categorical radical consists of
maps vanishing on the semisimple tops. Such a map has all its
return composites in nilpotent endomorphism ideals. Conversely
a nonzero map on tops admits a reverse map on tops making the
composite the identity on some simple summand. Lift the reverse
map by projectivity. The identity minus the composite cannot
be invertible, giving the radical test.

Pull this ideal back to the integral category and quotient the
Hom groups by it. The result is \(\proj\!-\!R_i\), by the
idempotent lifting and corner description of Hom groups modulo
the nilpotent kernel. The centre of the latter category is
\(Z(R_i)\), by evaluation of natural endomorphisms of the identity
on the regular object and then on sums and summands. Its primitive
central idempotents are the \(\epsilon_C\), since \(R_i\) spans
\(A_i\). The objects on which \(\epsilon_C\) acts as the identity
after reduction are precisely \(\add(G_C)\). To see the reverse
inclusion lift an idempotent in a matrix ring over
\(\epsilon_C R_i\) to one over \(e_C E_i e_C\) and use lifting of
isomorphisms. This argument allows nonzero radical corners between
different blocks.
\end{remark}

\subsection{Common powers in one block}

\begin{lemma}\label{lem:powers}
Let \(P,Q\) generate the same idempotent complete additive
category \(\cA\) under sums and summands, and suppose both have
nonzero classes in rational \(K_0(\cA)\). Their positive rational
rays satisfy
\begin{equation}\label{eq:p11-power-ray}
\Q_{>0}[P]=\Q_{>0}[Q]\quad\Longleftrightarrow\quad P^{\oplus m}\simeq Q^{\oplus n}\quad\text{for some }m,n>0.
\end{equation}
\end{lemma}
\begin{proof}
One direction follows by additivity. For the other clear the
rational ratio and then kill the resulting torsion difference by
a positive multiple. We have objects \(A=P^{\oplus a}\) and
\(B=Q^{\oplus b}\) with equal integral classes. Group completion
gives \(A\oplus W\simeq B\oplus W\) for some \(W\).
It is a summand of both \(A^{\oplus k}\) and \(B^{\oplus l}\)
for some positive \(k,l\), since both generate. Adding the
respective complements yields
\begin{equation}\label{eq:p11-display-47}
A^{\oplus(k+1)}\simeq A^{\oplus k}\oplus B,\qquad
 A\oplus B^{\oplus l}\simeq B^{\oplus(l+1)} .
\end{equation}
Starting with \(k+l\) copies of \(A\), use the first
isomorphism \(l\) times and then the second \(k\) times.
This gives \(A^{\oplus(k+l)}\simeq B^{\oplus(k+l)}\).
\end{proof}

Both generator assumptions matter here. The argument uses the
complements on opposite sides and requires no cancellation rule
for the monoid of actual projectives.

\subsection{Evaluation}

Put
\begin{equation}\label{eq:p11-evaluation-generators}
V_i=\bigoplus_{C\subset i}G_C^{\oplus m_C},\qquad E_i^V=\End_{E_i}(V_i).
\end{equation}
Each \(V_i\) contains the regular object as a summand and is a
progenerator. Since \(G_C^\vee=E_i e_C\), evaluation gives
\begin{equation}\label{eq:p11-display-48}
U_{ij}(G_C,G_D)=e_C L_{ij}e_D,\qquad
 U_{ij}(V_i,V_j)=\bigoplus_{C,D}
                           \Mat_{m_C,m_D}(e_C L_{ij}e_D).
\end{equation}
On three supported entries the maps in \eqref{eq:tau} give zero
unless all adjacent block and copy indices agree. On a matching
triple they give exactly the old corner contraction. Thus the
evaluated form is \(T^\mm\). The adjoint rings are
\(E_i^V=\End_{E_i}(V_i)\) by Lemma~\ref{lem:blocks}.

The Morita equivalence
\(F_i^V:\proj\!-\!E_i^V\to\cP_i,\ A\mapsto A\otimes_{E_i^V}V_i\)
takes each regular block of the new ring to
\(G_C^{\oplus m_C}\). For the other endpoint use the natural map
\begin{equation}\label{eq:morita-dual}
\begin{split}
 V_i^\vee\otimes_{E_i^V}\Hom_{E_i^V}(A,E_i^V)
 &\longrightarrow \Hom_{E_i}(A\otimes_{E_i^V}V_i,E_i),\\
 \psi\otimes f &\longmapsto
   \bigl(a\otimes v\longmapsto\psi(f(a)v)\bigr).
 \end{split}
\end{equation}
It is an isomorphism on free objects and hence on their summands.
Associating tensor factors gives
\begin{equation}\label{eq:p11-morita-functor}
U_{ij}^{T^\mm}(A,B)\simeq U^T_{ij}(F_i^V A,F_j^V B).
\end{equation}
Each contraction first applies \(f(a)\) and then \(\psi\), exactly
as in \eqref{eq:morita-dual}. This verifies preservation of the
pairing on pure tensors and hence everywhere.

\begin{theorem}[Classification by projective categories]\label{thm:ray}
For concise ordered models one has
\begin{equation}\label{eq:p11-display-50}
T\sim_{\st}T'\quad\Longleftrightarrow\quad
                         \cD(T)\simeq\cD(T').
\end{equation}
\end{theorem}

\begin{proof}
The preceding calculation proves invariance under repetition.
An integral isomorphism conjugates the balanced actions, and
transport on the actual lattices and projectives preserves all
the displayed data. This proves necessity.

For sufficiency let \(F_i\) and the natural isomorphisms give an
equivalence with block identification \(\sigma\). In each block
\(F_i(G_C)\) and \(G'_{\sigma C}\) have equal additive closures
and the same ray. Lemma~\ref{lem:powers} gives positive integers
\begin{equation}\label{eq:p11-transport-powers}
 F_i(G_C)^{\oplus m_C}\simeq(G'_{\sigma C})^{\oplus n_{\sigma C}}.
\end{equation} Sum over the blocks to obtain
\(u_i:F_i(V_i)\simeq V'_i\). The composite
\begin{equation}\label{eq:p11-display-51}
U_{ij}(V_i,V_j)\longrightarrow U'_{ij}(F_iV_i,F_jV_j)
      \xrightarrow{\,U'_{ij}(u_i,u_j^{-1})\,}U'_{ij}(V'_i,V'_j)
\end{equation}
preserves the form by the assumed compatibility and dinaturality.
Evaluation gives the required integral comparison, with profiles
legal on exactly the intrinsic blocks.
\end{proof}

\begin{corollary}\label{cor:evaluation}
Fix \(\cD(T)\). For each \(C\) take the isomorphism classes of
generators \(P_C\) of \(\cA_C\) lying on \(\rho_C\). The ordinary
integral classes over the stable class of \(T\) are their tuples
modulo self-equivalences of \(\cD(T)\), evaluated at
\(P_i=\bigoplus_{C\subset i}P_C\).
\end{corollary}

\begin{proof}
Choose \(m_C,n_C\) such that
\(P_C^{\oplus m_C}\simeq G_C^{\oplus n_C}\) by
Lemma~\ref{lem:powers}. Transporting the copy units of the left
side yields complete systems of size \(m_C\) in
\(\Mat_{n_C}(\Lambda_C)\), the actual block corners of
\(T^\nn\). By Lemma~\ref{lem:corners} their first corners
give an integral model of the required type. This model is the
evaluation on the \(P_i\), since projecting the three functors
to those summands restricts the contraction as in \eqref{eq:tau}.
Its full adjoint at \(i\) is \(\End_{E_i}(P_i)\), by taking the
first-copy corner of the block rule for this repetition.
The calculation \eqref{eq:morita-dual} now shows that the
equivalence from the evaluated model back to \(\cD(T)\)
sends its block generators to the \(P_C\).

Every stably equivalent model contributes such a tuple by sending
its own regular blocks through an equivalence in
Theorem~\ref{thm:ray}. Evaluation reconstructs the model.
Self-equivalences preserve evaluation up to isomorphism.
Conversely an isomorphism of two evaluations transports their
regular blocks, giving after the two preceding equivalences a
self-equivalence that matches the two tuples.
\end{proof}

The categorical ray also recovers the primitive scale. Under
\(\Hom_{E_i}(G_C,-)\), the category \(\cA_C\) identifies with
\(\proj\!-\!\Lambda_C\). On \(\rho_C\) the first point in the
image of integral \(K_0\) in \(K_0\otimes\Q\) is
\([G_C]/a_C(T)\). Indeed the reduced denominator of any rational
multiple in this image divides every local and rational multiplicity.
The patched module \(P_0\) in \eqref{eq:beta} attains the bound
since the class group is finite. The fibres in integral \(K_0\)
are translates of that class group, by torsion freeness of the
local projective groups.

\section{Examples separating the data}\label{sec:examples}

\subsection{A rational obstruction invisible at the finite places}

Let \(F=\Q(\sqrt5)\) and \(D=(-1,-1)_F\). Its norm at a real
embedding is the sum of four squares, so every nonzero element
has nonzero norm and \(D\) is a division algebra. It splits over
each finite completion \(K\) of \(F\). For odd residue characteristic
the two sets of residue values \(x^2\) and \(-1-y^2\) each have
more than half the size of the residue field. A common value
gives a solution of \(x^2+y^2=-1\), which lifts by Hensel's
lemma since one coordinate is nonzero in the residue field.
At two, \(X^2-X-1\) is irreducible modulo two. The residue field
is \(\F_4\), and a nontrivial cube root of unity lifts to \(\zeta\)
in \(K\). Take \(x=\zeta,\ y=\zeta^2\). In either case the matrices
\begin{equation}\label{eq:p11-display-52}
\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 \begin{pmatrix}x&y\\y&-x\end{pmatrix}
\end{equation}
anticommute and both square to \(-1\), yielding a splitting into
\(\Mat_2(K)\) by simplicity and dimension.

For a maximal order \(O\) the multiplication tensor
\(O\times O\to O\) has a single rank-one rational division vertex
per colour. At every finite place its three adjoint orders are
locally full matrix orders of size two, up to the opposite convention.
Indeed a maximal order in a split local algebra preserves a full
lattice by taking its span of any standard lattice, so equals the
endomorphism order of that lattice by maximality. Here we use
the usual localization of maximal orders, also obtained by patching
a larger local order if it existed \cite{Voight}. Local size two
is available everywhere, but it does not divide the rational rank.

\subsection{A finite-place obstruction and the necessity of the rays}

For a prime \(p\) and \(a,b>0\) take the action
\begin{equation}\label{eq:localexample}
T_{a,b}:(\Z^a\oplus p\Z^b)\times\Z\longrightarrow\Z^{a+b},
 \qquad (x,y)\longmapsto xy .
\end{equation}
The first order preserves both the input and output lattices, so
\begin{equation}\label{eq:p11-display-54}
E_{a,b}=\begin{pmatrix}
 \Mat_a(\Z)&\Mat_{a,b}(\Z)\\
 p\Mat_{b,a}(\Z)&\Mat_b(\Z)
 \end{pmatrix}.
\end{equation}
The other orders are \(\Z\). At \(p\), reduction of the two
diagonal blocks has kernel whose square lies in \(p E_{a,b,p}\).
It follows that the semisimple residue ring is
\(\Mat_a(\F_p)\times\Mat_b(\F_p)\). For \(a=1,b=n-1\) the
rational maximum \(n\) is arbitrary, while the first
simultaneous scale is one.

The examples \(T_{1,4}\) and \(T_{2,3}\) have the same rational
ranks \((5,1,1)\) and the same scales. The data of
Section~\ref{sec:categorical} become equivalent if the rays
are omitted. Indeed for the diagonal idempotents of \(E=E_{1,1}\)
use \(V=(e_1E)^{\oplus a}\oplus(e_2E)^{\oplus b}\) at colour one.
This is a progenerator with endomorphism ring \(E_{a,b}\).
The coordinate projections identify the evaluated tensor with
\eqref{eq:localexample}. Formula~\eqref{eq:morita-dual} identifies
the paired functors, using the regular objects at the other two
colours. Stable equivalence would require
\(\{m,4m\}=\{2n,3n\}\) for the local residue capacities.
Summing gives \(m=n\), which is impossible. Thus both the full
local type and the ray condition have content beyond the gcd.

\subsection{A genus root without an integral root}

For the ring of integers \(O\) of a number field and a projective
\(O\)-module \(P\) of positive rank \(k\) consider
\begin{equation}\label{eq:p11-module-action}
L(P):P\times O\to P,\qquad (x,y)\longmapsto xy.
\end{equation}
The first block order is \(\End_O(P)\). Its regular class goes
under Morita equivalence to the class of \(P\), which under
the Steinitz isomorphism
\begin{equation}\label{eq:p11-display-55}
K_0(O)=\Z\oplus\Pic(O)
\end{equation}
is \((k,[\det P])\) \cite[\S2]{Yu}, \cite[II.2.6--2.7]{Weibel}.
Here \(\det P=\bigwedge_O^k P\). The other two rational ranks
are one. Since \(P\) is locally free the first scale is \(k\).
Theorem~\ref{thm:roots-intro} gives division by \(s\mid k\)
exactly when \([\det P]\in s\Pic(O)\).

Take \(O=\Z[\omega]\), \(\omega^2=-5\), and \(I=(2,1+\omega)\).
This ideal has index two, its square is contained in \((2)\)
and equality follows from the norms. It is nonprincipal since
\(x^2+5y^2=2\) has no integral solution. The Minkowski bound
\((2/\pi)\sqrt{20}<3\) gives an ideal of norm at most two
in every class, and there is exactly one ideal of norm two
from the unique root of \(X^2+5\) modulo two. Thus
\(\Pic(O)\simeq\Z/2\Z\). It follows that \(L(O\oplus I)\) has
first scale two and yet cannot be divided by two integrally.
In particular even the existence of a minimum-genus representative
in a stable class does not imply that it is an exact root of a
specified member.

\subsection{Two failures of uniqueness}

The rank-one tensors \(L(O)\) and \(L(I)\) are primitive.
An integral isomorphism would be semilinear on the first site,
since it transports the rational centroid and its action on that
site. Every field automorphism fixes \(O\) as a set. An image
of \(O\) by such a semilinear isomorphism is a principal fractional
ideal, a contradiction. Nevertheless \(I\oplus I\simeq O^2\).
Here is an integral witness in the bases \((1,\omega)\) of
\(O\) and \((2,1+\omega)\) of \(I\). The matrices of multiplication
by \(\omega\) and the change of lattice are
\begin{equation}\label{eq:explicit}
W_O=\begin{pmatrix}0&-5\\1&0\end{pmatrix},\quad
 W_I=\begin{pmatrix}-1&-3\\2&1\end{pmatrix},\quad
 U=\begin{pmatrix}
 1&-1&0&-3\\0&2&1&1\\1&2&1&-1\\-1&1&0&2
 \end{pmatrix}.
\end{equation}
Direct multiplication gives \(\det U=1\) and
\(\diag(W_I,W_I)U=U\diag(W_O,W_O)\).
Using \(U\) on the first and output sites intertwines the
entire action, since \(O\) is generated by \(\omega\).
Thus the rank-two free tensor has two nonisomorphic roots at
its largest profile.

The rank-four free model has \(L(O)\) as a root at factor four
and \(L(O\oplus I)\) as a root at factor two, both primitive.
Indeed the two copies of \(I\) are combined by \eqref{eq:explicit}.
For every \(N\ge1\), the free model \(L(O^{2^N})\) has as
primitive roots
\begin{equation}\label{eq:p11-display-57}
L(O),\qquad L(O^{2^i-1}\oplus I)\quad(0\le i<N).
\end{equation}
Each model in the list involving \(I\) either has rank one or
has a nonsquare determinant at a power of two. Its required
repetition uses an even number of copies of \(I\), so gives the
free model. Different ranks are already distinguished by the
site dimensions. The two rank-one cases were separated above.
This proves unbounded failure of uniqueness within a single
number field.

\subsection{The least multiplier can exceed the order of the obstruction}

Set \(O=\Z[\omega]\) with \(\omega^2=-14\). We have
\(\Pic(O)\simeq\Z/4\Z\), generated by
\(\mathfrak q=(3,1+\omega)\). Indeed the discriminant is
\(-56\), and \((2/\pi)\sqrt{56}<5\). There is one prime
\(\mathfrak p\) above two, of norm two, and two conjugate primes
of norm three. Every ideal of norm four is \(\mathfrak p^2=(2)\).
This leaves at most the four classes of
\(O,\mathfrak p,\mathfrak q,\overline{\mathfrak q}\).
The norm \(x^2+14y^2\) never takes values two or three and takes
the value nine only on \(\pm3\). Thus \(\mathfrak p\) has order
two and \(\mathfrak q^2\) is nonprincipal, as \((3)\) has the two
distinct prime factors above three. These facts force the asserted
cyclic group.

At the first block of \(L(O\oplus\mathfrak q)\) the obstruction
has order two modulo \(2\Pic(O)\). Its two representatives in
\(\Pic(O)\) both have order four. Thus the least multiplier in
Proposition~\ref{prop:least} is four. In particular multiplying
just by the order of the obstruction need not make full division
possible at the new scale.

\subsection{A permanent obstruction on an annulus}

Let \(P\) be a finite simplicial triangulation of an annulus
and take its barycentric subdivision \(\Delta\). The three colours
are the vertices, edges and triangles of \(P\), and the faces of
\(\Delta\) are flags \(v\in e\subset d\).
Use the field \(F=\Q(\sqrt{-5})\), with all ranks one, and take
the direct sum of copies of its ring of integers \(O\) on the
edges of each of the three \emph{bilinear} sites, including
the output. The third cyclic site then uses the trace dual.
All three adjoint algebras are diagonal products of \(F\),
as in \cite[Lemma~9.1]{P10}.

For clarity, the links are connected by the manifold condition
at vertices, by incidence between endpoints and cofaces at edges,
and by the triangle boundary at faces. In the quiver calculation
of Section~\ref{sec:intrinsic}, a nonzero component of a map
\(P_h\to P_i\) at a common source forces every outgoing link
arrow there for \(i\) to occur for \(h\), and propagates nonvanishing
along it. At a common target the reversed inclusion holds for
incoming arrows, again with propagation. For distinct vertices
in a common face, their two incident edge sets there are distinct
and have equal sizes. This rules out a nonzero map at that
face and hence also at every common edge. For distinct edges in
a common face, their endpoint sets are distinct of size two,
which rules out a nonzero map there and then at any common vertex.
For distinct faces through one vertex, the two incident edge
sets at that vertex are distinct, which rules out a nonzero
map there and then at any common edge. This proves diagonality.

Marked comparisons now act by edge scalars satisfying the
triangle cocycle equations, by the proof of Lemma~\ref{lem:char}.
A local stabilizer has unit scalars on all edges. Conversely
each unit-valued character has a unit-valued lift by the tree
section. Since \(H_1(\Delta,\Z)=\Z\), choosing a generator gives
\begin{equation}\label{eq:p11-display-58}
\cH_\Theta\simeq
 \mathbb A_{F,f}^\times/(F^\times\widehat O^\times)
 \simeq\Pic(O)\simeq\Z/2\Z .
\end{equation}
Each allowed outer label has a lift preserving the displayed
standard model, by relabelling edges and applying a field automorphism.
Thus the action fixes one point and hence both. A second model
is obtained by assigning to the generator an idele for \(I\),
using the tree section on each completion and patching the
resulting lattice triples. These two models agree rationally
and at every finite place, even with the marking fixed, but no
pair of legal amplifications makes them integrally isomorphic.
The example isolates the part of the arithmetic obstruction
that survives every repetition.

\section{Specializations and classical antecedents}\label{sec:earlier}

We compare the classification with the earlier comparison theorems
\cite{P9,P10}. We use their ordered sites and retain the
finite levels, their actual lattice representatives and the
comparison maps. The stable invariant alone forgets the differences
exhibited in Section~\ref{sec:examples}.

\subsection{A single genus and a finite family of genera}

Fix a marked model \(L\) with datum \(\theta\) at its actual ranks.
The maps \eqref{eq:holmap} identify all its repeated torsors with
\(\cP_\theta\). Two marked classes over two such levels with the
same point become classes over a common level by taking least
common multiples. Proposition~\ref{prop:separation} then identifies
the two classes after a further repetition. Surjectivity of
\eqref{eq:torsor} gives the canonical bijections
\begin{equation}\label{eq:p11-display-59}
\varinjlim_{\mm}\Gen^\#(L^\mm)
       \simeq\cP_\theta\xrightarrow[\text{origin }L]{\ \sim\ }
       \cH_\theta .
\end{equation}
Here every level contains the full marked genus. This proves
the fixed-genus statement of \cite[Theorem~4.5]{P10}, including
its universal property for compatible set-valued maps.

For a finite family of given marked genera take at their actual
ranks the integers
\begin{equation}\label{eq:p11-display-60}
d_C^{\rm rat}=\gcd_{v\in C}r_v,\qquad
 D=\lcm_{\text{all genera and }C} d_C^{\rm rat},
 \qquad m_C^0=D/d_C^{\rm rat}.
\end{equation}
Take \(q\ge2\) divisible by all the norm exponents in this
family. A comparison after any repetitions identifies the minima,
and hence matches the vectors \(r_v/d_C^{\rm rat}\). In a matched
block the rational gcd at minimum level is
\(d_C^{\rm rat}/a_C\). This common integer shows that the two
\(m^0\)-repetitions have the same scale
\(D/(d_C^{\rm rat}/a_C)\) over the identified minimum.
Consequently their local orbits agree and their torsor points
correspond. Repeating uniformly by \(q\) suffices for an actual
comparison. Conversely an arrow at the \(m^0\)-levels preserving
the local orbits and the points gives such an isomorphism after
the same \(q\). This proves the three-way test of
\cite[Theorem~4.7]{P10}, with the same affine transports because
they are induced by the rational lifts on the lattice tuples.
In particular this prior finite-family result already treats
a given pair. The passage to a minimum in
Proposition~\ref{prop:minimum} makes the underlying object
independent of the collection.

For an unmarked genus keep all marking sectors. At each prime
a local comparison induces a local outer label. Its choices
modulo the marked orbit give the possible marked local orbits
in that unmarked genus. Away from finitely many primes the
split matrix lattices over the local rings of integers are
standard. Every admissible permutation there lifts integrally
in the standard frames. Thus independent choices at the
exceptional primes yield finitely many sectors, each realizable
by patching. On their disjoint union the comparisons are induced
by one rational label at a time. For a prescribed observation
apply the repetition map and impose membership in the desired
target orbit. Intersect these inverse images for all observations
and quotient by the allowed source comparisons. This recovers
the unmarked fibre rule, provided the observations descend to
the source orbits. A marked formulation is needed when the
profiles themselves depend on a marking. At each target one
must use the labels at its actual ranks. A change of ranks may
create extra symmetries, so arbitrary nonuniform unmarked
observations need not be a directed system.

\subsection{One triangle and its norm diagram}

Over a separable coefficient algebra, a single composition has
one triangle for each simple factor. Each \(J_i=0\), and
\(\T_f=\T_0=1\). In bilinear notation the balanced orders are
\begin{equation}\label{eq:p11-display-61}
\begin{aligned}
 E_1&=\{a:aL_{12}\subseteq L_{12},\quad aL_{13}\subseteq L_{13}\},\\
 E_2&=\{a:L_{12}a\subseteq L_{12},\quad aL_{23}\subseteq L_{23}\},\\
 E_3&=\{a:L_{23}a\subseteq L_{23},\quad L_{13}a\subseteq L_{13}\}.
\end{aligned}
\end{equation}
Use one multiplicity per colour, hence repeat all blocks of
that colour together. This defines the rectangular operation
even if some simple factors are glued.

The proof of Proposition~\ref{prop:configuration} may start
at any actual level. With \(X_i=X(E_i)\), \(B_i=B(E_i)\)
as in \eqref{eq:normgroup}, it gives the orbit of \(\prod_i X_i\)
under the one simultaneous stabilizer action. An observation
at \(\mm\) keeps \(X_i\) when \(m_i=1\), and otherwise takes
\(m_i\nu_i\) into \(B_i\), translating by \(m_i\delta_i\).
These are the sets and maps of
\cite[Theorems~1.3--1.6]{P9}; for the norm and transition maps, see
\cite[Lemma~3.1 and Proposition~3.2]{P9}. For every \(i\), choose
\(e_i\ge2\) congruent to one modulo the corresponding norm
exponents in all sectors. Repeating just at \(i\) by \(e_i\)
replaces exactly \(X_i\) by its norm. Each proper observation
has some \(m_i>1\) and factors as a map of orbit sets through
that replacement, by multiplying this norm by \(m_i\) and
performing the other indicated operations. This also respects
the outer transports. Their affine shifts are multiplied by the
repetition numbers, since the representative of a transport is
itself repeated. Multiplicities constant on each colour preserve
the rank comparisons across the simple factors. Thus the three
observations detect precisely what is detected by all proper
ones (\cite[Proposition~4.1 and Theorem~4.2]{P9}). The resulting
relation can involve actual rank-one norm fibres and a coupled action.

In detail, normalize a marked tuple to a fixed representative of
its norm orbit. The residual group is
\(G=\ker(\delta_1,\delta_2,\delta_3)\). View the action as a left
action using inverses, and put \(G_i=\Stab_G(x_i)\). Each normalized
observation tests one complementary pair of coordinates up to \(G\).
Matching the first two to those of \(x\) leaves the third equal to
\(g x_3\) for some \(g\in G\). Matching the other two pairs is
equivalent to \(g\in G_1G_3\cap G_2G_3\). The remaining choices give
precisely
\begin{equation}\label{eq:p11-display-62}
(G_1\cap G_2)\backslash(G_1G_3\cap G_2G_3)/G_3 .
\end{equation}
This is a set of double orbits, with no normality requirement.

For a subgroup of labels fixing an ordinary marked class,
the group of its actual integral lifts maps onto that subgroup,
with kernel the marked integral automorphisms. A coherent choice
of lifts is exactly a section as groups, by the multiplication
law for the lifts. This is the same arithmetic extension as
in the one-triangle descent problem (\cite[Propositions~5.1--5.3]{P9}),
since both the lattices and the arrows are unchanged. Passing to the finite permutation
image can lose the kernel and does not decide this splitting
question.
\subsection{The projective-corner fibre and determinant configuration}

Fix a rectangular \(\mm\) in the single composition problem.
Let \(S_\mm\) be the set of tuples of isomorphism classes of
finite projective right \(E_i\)-modules with
\(P_i^{\oplus m_i}\simeq E_i^{\oplus m_i}\).
Let \(\mathcal Q_\mm\) consist of isomorphism classes of tuples
of invertible \(E_i\)-bimodules \(Q_i\) satisfying the same
right-module condition, with isomorphisms
\begin{equation}\label{eq:p11-display-63}
Q_i\otimes_{E_i}L_{ij}\simeq L_{ij}\otimes_{E_j}Q_j
       \qquad (ij=12,23,13)
\end{equation}
such that moving across \(12\) and \(23\) before composing gives
the same map as composing and moving across \(13\).
Tensor product gives a group. The power condition is closed under
composition by tensoring a trivialized power with the other
bimodule, and under inversion by tensoring with its inverse.
The group acts on \(S_\mm\) by right tensor product. Then
\begin{equation}\label{eq:r5}
\{[X]:X^\mm\simeq T^\mm\}\simeq S_\mm/\mathcal Q_\mm .
\end{equation}

Indeed, form the three bilinear edges
\(P_i\otimes_{E_i}L_{ij}\otimes_{E_j}P_j^\vee\)
with composition by contraction. Their repetitions are the
original repeated edges by the power isomorphisms. Conversely
transport the copy units of \(X^\mm\) to \(T^\mm\).
Applying their first idempotents to \(E_i^{m_i}\) gives just
these \(P_i\), by Lemma~\ref{lem:corners}. Applying the same
idempotents to free matrix edges proves the evaluation formula
without any flatness assumption. Locally the \(P_i\) are regular,
by Lemma~\ref{lem:local}, so the resulting model is in the
original genus and has vertex orders \(\End_{E_i}(P_i)\).
For an isomorphism of two such evaluations let \(P_i'\) carry
the left action of \(\End_{E_i}(P_i)\) induced on the other
endomorphism ring. The Morita bimodule
\(Q_i=P_i^\vee\otimes_{\End_{E_i}(P_i)}P_i'\)
is invertible and \(P_i\otimes_{E_i}Q_i\simeq P_i'\).
Taking \(m_i\) copies proves the right-module condition.
Applying the inverse Morita functors to the edge isomorphisms
gives the displayed moves and their compatibility. Conversely
these moves cancel the \(Q_i\) against their duals in each
evaluation and preserve composition. This proves \eqref{eq:r5},
the projective-corner fibre in this setting, with semilinear moves permitted.

For a commutative separable coefficient algebra the rational
adjoints are products of split matrix algebras. The norm maps
are bijective even at level one. The proof of
Lemma~\ref{lem:norm} applies to every nontrivial special linear
factor, and the size-one factors have trivial norm kernel.
Put \(B=\prod_i B_i\), let \(N\) be the simultaneous translation
image, and write \(P_\mm(b_i)=(m_i b_i)\). This recovers the determinant configuration of \cite[Corollary~3.4]{P9},
\begin{equation}\label{eq:p11-display-65}
B/N\longrightarrow B/P_\mm N,\qquad
             b+N\longmapsto P_\mm b+P_\mm N.
\end{equation}
For a family of observations the joint kernel is
\begin{equation}\label{eq:p11-joint-determinant}
\frac{\bigcap_\mm(N+\ker P_\mm)}{N}.
\end{equation}
because a
vanishing observation means \(P_\mm b=P_\mm n\) for some
\(n\in N\). In particular one must keep the embedding of \(N\).
The sector and target-orbit rule above then yields the unmarked
fibres described in \cite[Theorem~1.6 and Section~5.2]{P9}.

\subsection{Projective composition and the common twist}

Let \(O\) be the ring of integers of a number field and use the
Hom lattices between projective \(O\)-modules of ranks \(n_i\).
Locally choose bases. A triple of vertex matrices preserving the
Hom lattices consists of integral invertible matrices times a
common scalar. To check this, diagonalize each matrix by the
local elementary divisor theorem, using independent integral
basis changes. Equality of the rectangular lattices forces every
difference between elementary divisor valuations at adjacent
vertices to be zero. Hence all valuations agree.
For \(C=\Pic(O)\) the resulting scalar twist is
\(t_n(z)=(n_i z)_i\) on the Steinitz classes. With
\(\pi_n:C^3\to D_n(C)=C^3/t_n(C)\), the observation becomes
\begin{equation}\label{eq:p11-display-66}
A_\mm:D_n(C)\longrightarrow D_{n\odot\mm}(C),\qquad
             [x_i]\longmapsto[m_i x_i].
\end{equation}
This identifies the projective Hom diagram of \cite[Section~6.10]{P9}.
In particular \(\ker A_\mm=\pi_n(\bigoplus_i C[m_i])\)
by subtracting one common twist.

For completeness, take a nonempty finite observation family and put
\begin{equation}\label{eq:p11-gcd-observations}
g_i=\gcd_\mm m_i,\quad h_i=n_i g_i,\quad \lambda_{ij}=\gcd_\mm\lcm(n_i m_i,n_jm_j).
\end{equation}
The common kernel modulo \(\pi_n(\bigoplus_i C[g_i])\) is
\begin{equation}\label{eq:p11-display-67}
\frac{\{(z_i)\in C^3:z_i-z_j\in C[\lambda_{ij}]\ \forall i,j\}}
      {\diag C+\bigoplus_i C[h_i]} .
\end{equation}
Indeed each coordinate in the common kernel belongs to
\(\bigcap_\mm(n_iC+C[m_i])=n_iC+C[g_i]\), since the torsion
subgroups are nested on any fixed primary component.
Write \(x_i=n_i z_i+w_i\) with \(w_i\in C[g_i]\).
At observation \(\mm\) the cosets \(z_i+C[n_i m_i]\)
must have a common point. On each primary component their
subgroups are nested, so pairwise intersection suffices.
Intersecting the resulting tests over \(\mm\) gives the numerator.
Changing \(w_i\) or taking another preimage changes \(z_i\)
by \(C[h_i]\), and changing the common twist adds a diagonal
tuple. This proves the common-twist quotient (see also \cite[Section~10.3]{P10})
without a splitting assertion. Its refinements for prescribed
observation families concern this same diagram.
\subsection{Scalar multiplication and linked units}

Take a finite \'etale rational algebra \(A\) and three full
lattices with \(L_1 L_2\subseteq L_3\).
Write \(D=(A\otimes\Af)^\times,\ k=A^\times\),
\(R_i=(L_i:L_i)\), \(U_i=\widehat R_i^\times\), \(U_*=\prod_i U_i\)
where the last product is taken inside \(D\). Put
\begin{equation}\label{eq:p11-display-68}
\partial(a,b,c)=ab/c,\quad D_0=\ker(\partial:D^3\to D),\quad
 k_0=k^3\cap D_0,\quad U_0=(U_1\times U_2\times U_3)\cap D_0 .
\end{equation}
The map from vertices to sites takes
\((g_1,g_2,g_3)\) to \((g_1/g_2,g_2/g_3,g_1/g_3)\).
Its image is \(D_0\), with the diagonal kernel. The rational
image is \(k_0\) and the stabilizer image is \(U_0\),
because the local scalar stabilizers are exactly the multiplier
units. Thus the fixed marked genus is a torsor under
\begin{equation}\label{eq:p11-multiplication-class}
C=D_0/(k_0 U_0).
\end{equation}

More precisely, let \(\mathcal X\) be the product of the three
sets of embedded global lattices of the given individual local
scalar types, before imposing product inclusion. It is a torsor
under \(\prod_i(D/U_i)\) by patching. Its quotient
\(W=\mathcal X/D_0\) is a \(D/U_*\)-torsor.
Write \(\pi:\mathcal X\to W\) and take an admissible point
\(w\in W\). An object with specified identification of its image to \(w\)
is a pair \((X,r)\), where \(r\in k\) and \(r\pi(X)=w\).
Before strictification the individual triple \(X\) need not itself
satisfy the product inclusion associated with that fixed identification. An arrow \(a\in k^3\) satisfies
\(X'=aX,\ r'\partial a=r\). The arrow \((r,1,1)\) takes the
pair to one having second coordinate one. Between those strict
objects the arrows are exactly \(k_0\). Equivalently, with $\mathcal X_w=\pi^{-1}(w)$, this realizes the compatibility fibre with all its arrows (here $\times^h$ denotes the groupoid homotopy fibre product and $\{w\}$ has only its identity arrow):
\begin{equation}\label{eq:p11-strict-fibre}
[\mathcal X_w/k_0]\simeq[\mathcal X/k^3]\times^h_{[W/k]}\{w\}.
\end{equation}

The difference group of the individual classes in this fibre is
\begin{equation}\label{eq:p11-multiplication-image}
B=\ker\left(\partial:\prod_i D/(kU_i)\to D/(kU_*)\right).
\end{equation}
There is an exact sequence
\begin{equation}\label{eq:p11-display-69}
1\longrightarrow
 \frac{k\cap U_*}{R_1^\times R_2^\times R_3^\times}
 \longrightarrow C\longrightarrow B\longrightarrow1 .
\end{equation}
Indeed any defect in \(kU_*\) can be cancelled by a rational
triple and a triple of local units, giving surjectivity.
For a class in the kernel write a representative as \(a u\)
with \(a\in k^3,\ u_i\in U_i\). The element
\((\partial a)^{-1}=\partial u\) lies in \(k\cap U_*\),
well-defined modulo the three rational unit groups.
Conversely, for \(\eta=\partial u\in k\cap U_*\) use
\((1,1,\eta)u\in D_0\), which inverts this construction.
This identifies the linked unit kernel without any invertibility hypothesis on the site lattices, recovering the sequence of \cite[Proposition~6.3]{P9}.
Under labels preserving the datum the two torsors and the
projection are equivariant. Given an origin in the \(B\)-torsor
with cocycle \(b\), an origin above it gives a cocycle in \(C\)
lifting \(b\). Changing just that lift changes the cocycle by
a coboundary in \(\ker(C\to B)\). Conversely the lifted cocycle
defines the corresponding affine action by translation after
the linear action. This is the corresponding relative cocycle description. These identifications concern comparison and
descent. They leave separate applications to exact catalysts
outside the present claims.

\subsection{A natural operation}

\begin{proposition}\label{prop:sum}
Direct sum makes the stable classes of concise ordered models
a commutative monoid with identity the empty model. On marked
minimum data it takes disjoint unions, and on marked torsors
it takes products with the pair of distinguished points.
\end{proposition}

\begin{proof}
Use the direct sum at each cyclic site, with the form
\begin{equation}\label{eq:p11-sum-form}
(t\oplus u)((x,x'),(y,y'),(z,z'))=t(x,y,z)+u(x',y',z').
\end{equation} Every mixed contraction is zero.
To exclude an off-diagonal balanced map from the outgoing
first summand to the second, test its balancing identity with
the other two arguments in the second summand. The opposite
side vanishes and concision forces the component to be zero.
The same test with summands or incoming and outgoing slots
exchanged excludes all off-diagonal entries. Thus the balanced
orders are products, so the blocks and their scales are obtained
by disjoint union. The restriction to the original blocks recovers
each legal profile, and their independent repetitions commute
with direct sum. This proves well-definedness. Associativity
and commutativity follow from the usual identifications of
lattices. The marked comparison groups, simultaneous stabilizers
and characters are products, hence \eqref{eq:torsor} and
\eqref{eq:eta} give the asserted pair. Outer labels may later
permute isomorphic components.
\end{proof}

On the rational connected components of the reduced support put
the equivalence relation generated by meeting a common integral
block at any colour. Denote the set of classes by \(\Pi(T)\).

\begin{theorem}[Direct-sum decomposition and cancellation]\label{thm:directsum}
The nonzero indecomposable direct summands of a concise model
are indexed by \(\Pi(T)\), uniquely up to integral isomorphism
and permutation. Legal repetition preserves these summands.
If \(\mathcal I_{\st}\) denotes the isomorphism classes of nonzero
indecomposable stable data, the monoid and its group completion are
\begin{equation}\label{eq:p11-display-70}
\mathcal M_{\st}^{\oplus}\simeq
      \bigoplus_{\xi\in\mathcal I_{\st}}\Z_{\ge0},\qquad
 \operatorname{Gr}(\mathcal M_{\st}^{\oplus})\simeq
      \bigoplus_{\xi\in\mathcal I_{\st}}\Z .
\end{equation}
In particular \(T\oplus V\sim_{\st}T'\oplus V\) implies
\(T\sim_{\st}T'\).
\end{theorem}

\begin{proof}
For the classical centroid approach to bimap decomposition see
\cite[Proposition~6.4]{Wilson} and the attribution there to
Myasnikov. A direct-sum projection is an idempotent of the cyclic
centroid, the ring of triples giving the same form value upon
application to any one argument. On a given slot its action
commutes with both endpoint actions. Indeed one may move a
centroid operator and an endpoint operator to the two other
arguments separately, then use concision. Thus a rational centroid
element acts by a central scalar on each edge. The scalars agree
around each triangle. The connected links allow any two faces at
a vertex to be joined by faces successively sharing an edge, so
the scalars agree on each whole connected component.
The rational centroid is therefore \(\prod_\lambda F_\lambda\).
Every rational splitting is a partition of these components.
By the product calculation in Proposition~\ref{prop:sum}, an
integral splitting cannot separate vertices in the same integral
block.

Conversely let \(U\) be a union of classes of \(\Pi(T)\).
Its rational projector \(z_{c,U}\) at each colour is central in
\(S_c\), since no balanced map connects distinct rational components.
Its semisimple image belongs to \(R_c\), being a sum of integral
block projectors. Lift that image to an idempotent of \(E_c\).
The lift is conjugate to \(z_{c,U}\) by a rational radical unit,
so by centrality it equals \(z_{c,U}\). The projector itself is
integral. On each slot both endpoint projectors induce exactly
the same projection. Hence the three lattices split simultaneously
and all mixed contractions vanish. This proves the description
of all integral splittings and the uniqueness of the finest one.

The block rule preserves the incidence of components with blocks.
A stable comparison permutes the indecomposable summands and
restricts to legal stable comparisons between the matched
summands. Conversely these comparisons can be added by
Proposition~\ref{prop:sum}. A stable class is therefore determined
by its finite multiset of indecomposable stable data, proving
the formulas and cancellation.
\end{proof}

Cancellation of a common direct summand is distinct from the
question of recovering an ordinary class in
Theorem~\ref{thm:cancel}. The free abelian group above has no
asserted identification with the groups \(K_0(\Lambda_C)\).
The roles of ordinary \(K_0\) here are the regular class in
exact division and the positive rays for independent repetitions.
\subsection{Classical inputs and scope}

Three parts of the construction have close precedents. In particular, Levy, Robson and Stafford \cite[Lemma~5.11]{LevyRobsonStafford} give the matrix-root criterion for endomorphism rings of modules of the form $S^{n-1}\oplus L$ via the genus class group. The network argument here applies the actual corner criterion simultaneously on the intrinsic integral blocks, without treating marginal roots as unrelated choices.

The local multiplicity argument is the projective case of
Krull--Schmidt theory \cite[Proposition~4.1 and Theorem~4.2]{Krause}.
The Steinitz theorem for Dedekind domains and the relation between
determinant, the Picard group and \(K_0\) are classical
\cite[\S2]{Yu}, \cite[I.3 and II.2]{Weibel}.
The reduction to locally free classes uses the theory of orders.
Swan's result for maximal orders \cite{Swan} and the more general
order formulation in \cite[Theorem~2]{Yu} have different hypotheses.
The latter is needed when integral congruences are present.
The comparison at rank two and above leaves the actual class
sets at rank one intact, as required for the exceptional phenomena
in \cite{SmertnigVoight}.

Powers already occur in the study of genera of modules.
Jacobinski's Proposition~2.8 \cite{Jacobinski} gives a uniform
power comparison for lattices over an order. Further work on
power cancellation, direct summands and categorical genera
includes \cite{Guralnick,GuralnickLevy,Drozd}. In particular
\cite[\S2]{Drozd} treats patching and class groups in additive
categories. There is a direct precursor for rational rays.
Bass \cite[\S16, after (16.2) and Proposition~(16.3)]{Bass}
compares faithful projectives over commutative rings by allowing
independent numbers of copies on the two sides, relating the
comparison to rationalized projective classes up to scalar.
We use only positive proportionality and prove the required
common-power assertion for two additive generators in
Lemma~\ref{lem:powers}. We need no assertion that every unit
in a rationalized Grothendieck ring comes from a positive class.

Morita equivalence and the Picard group already interact with
incidence diagrams in \cite{HaefnerHolcomb}. Wilson
\cite[\S6]{Wilson} develops the scalar rings, matrix inflation
and full-idempotent condensation of bimaps. Bhargava's higher
composition laws \cite[\S3.3, Theorems~11--12]{Bhargava}
and their Dedekind-domain treatment in \cite{ODorney} relate
balanced ideal data and orientations to integral orbit problems.
Their specified group actions and projectivity conditions matter.
The objects here allow arbitrary full site lattices, the full
ordered lattice isomorphisms, and independent changes of
multiplicity on the intrinsic blocks.

The structural results here combine those block rays with three
integral functors and one cyclic pairing, and give a minimum
marked genus, its arithmetic transports and the exact division
theory for a specified model. We make no claim of priority for
the isolated module or ring statements. The scope is the reduced
composition networks of Section~\ref{sec:intrinsic}. With extra
constraints tying the multiplicities of different blocks, the
least-common-multiple step or the removal of all the independent
factors can fail to respect the allowed profiles. Such constraints
and arbitrary tensors outside this class are not covered by the
classification theorem.

\section{Primitive root profiles and marked counts}\label{app:interval}

\subsection{The profile interval}

Fix a target \(T\) of scale \(\kk\) over \(\Theta\).
Use the groups \(B_C\) at the minimum level and let \(d_C\)
be the largest actual divisor of \(T\) on \(C\).
A witness profile is recorded on the blocks of the target,
using the identification induced by the witnessing isomorphism.
For each prime \(\ell\) write
\begin{equation}\label{eq:p11-display-71}
B_C(\ell)\simeq\bigoplus_{j=1}^r\Z/\ell^{e_j}\Z,\qquad e_j\ge1,\qquad
 e(C,\ell)=\min_j e_j,
\end{equation}
with \(e(C,\ell)=+\infty\) when the primary group is trivial.
Define \(d^-=(d^-_C)_C\) by
\begin{equation}\label{eq:lower}
v_\ell(d^-_C)=\min\{v_\ell(d_C),e(C,\ell)\}.
\end{equation}

\begin{theorem}[Primitive root interval]\label{thm:interval}
A profile \(\ta\) has a primitive integral witness
\(U^\ta\simeq T\) if and only if
\begin{equation}\label{eq:interval}
d^-\mid\ta\mid d .
\end{equation}
All intermediate prime exponents may be chosen independently
across all blocks. The result counts profiles with witnesses.
It allows distinct witnesses at a profile and permutations
identifying unmarked roots.
\end{theorem}

\begin{proof}
Every candidate profile divides \(\kk\) by \eqref{eq:scaling},
so assume \(\ta\mid\kk\) throughout.
Take a tuple \((h,x)\) representing \(T\) in
\eqref{eq:yk}, and write \(b_C=\nu_C^{(k_C)}(x_C)\).
Transport the marking from the target to a proposed root.
The map of tuples is \(\Omega\)-equivariant, so whenever a source
orbit maps to the chosen target orbit, a source representative
maps to \((h,x)\) itself. Its norm coordinate \(z_C\) satisfies
\(t_C z_C=b_C\). At \(t_C=1\) keep the original entry. In every
changed coordinate each solution lifts by norm surjectivity at
the smaller scale, and keeping \(h\) realizes these choices
simultaneously. By Lemma~\ref{lem:beta-coordinate} the remaining
test for primitivity is
\begin{equation}\label{eq:nondiv}
z_C\notin\ell B_C\qquad\text{for all primes }\ell\mid k_C/t_C .
\end{equation}
When this test is present, the smaller scale is greater than one,
so the norm is itself the actual group coordinate.

Fix \(C\) and a prime \(\ell\mid k_C\). Put
\(s=v_\ell(k_C)\), \(h_\ell=v_\ell(d_C)\) and \(u=v_\ell(t_C)\).
On the primary group the factor in \(t_C\) prime to \(\ell\)
is an automorphism preserving the test. The equation therefore
reduces to \(\ell^u z=b_{C,\ell}\), solvable exactly for
\(u\le h_\ell\). If \(u=h_\ell=s\), there is no further test.
If \(u=h_\ell<s\), a divisible solution would put the right
side in \(\ell^{h_\ell+1}B_C(\ell)\), contradicting maximality.
Thus all solutions pass. If \(u<h_\ell\), a divisible solution
exists since the right side belongs to \(\ell^{u+1}B_C(\ell)\).
All solutions are its translates by \(B_C(\ell)[\ell^u]\).
A nondivisible solution exists precisely if
\begin{equation}\label{eq:p11-display-75}
B_C(\ell)[\ell^u]\not\subseteq \ell B_C(\ell).
\end{equation}
On a cyclic summand this requires \(u\ge e_j\), and one such
summand suffices. Thus the allowed exponents are exactly between
\(\min(h_\ell,e(C,\ell))\) and \(h_\ell\). Primary decomposition
and the simultaneous tuple construction prove \eqref{eq:interval}.
\end{proof}

For \(B_C=\Z/2\Z\oplus\Z/8\Z\), \(k_C=8\), \(b_C=(0,4)\),
the largest actual divisor is four and the lower endpoint is
two. At factor two the solutions \((1,2)\) and \((0,2)\) give
a primitive and a divisible coordinate, respectively.
At factor four the solution \((0,1)\) is primitive.
The smallest cyclic exponent in \eqref{eq:lower} is essential.
\subsection{The marked distribution}

Fix a stable point \(\xi\), its lift \(h\in H_{\aux}\), and
a scale \(\kk\). Count each marked class in the fibre
\(F_\xi(\kk)\) of Theorem~\ref{thm:cancel} once. For a finite
abelian group \(B\) use \(B[t]=\ker(t:B\to B)\). Put
\begin{equation}\label{eq:p11-display-76}
D_C(k)=|B_C|\prod_{\ell\mid k,\ \ell\ {\rm prime}}
                  \left(1-\frac{1}{|B_C[\ell]|}\right).
\end{equation}

\begin{proposition}\label{prop:count}
In the marked fibre the joint obstruction map to
\(\prod_C B_C/k_C B_C\) is surjective with all fibres of the
same cardinality. In particular, for \(\ta\mid\kk\),
\begin{equation}\label{eq:prob}
\frac{\#\{[T]\in F_\xi(\kk):T\text{ admits a root of profile }\ta\}}
      {\#F_\xi(\kk)}
       =\prod_C \frac{1}{|B_C[t_C]|}.
\end{equation}
The number of marked primitive classes is
\begin{equation}\label{eq:burnside}
\frac{1}{|\Omega_0|}
 \sum_{\omega\in\Omega_0}
   \prod_{k_C=1}|\Fix_{X_C}(\omega)|
   \prod_{k_C>1}
    \left({\bf1}_{k_C\delta_C(\omega)=0}\,D_C(k_C)\right).
\end{equation}
Replacing \(D_C(k_C)\) by \(|B_C|\) counts the entire marked fibre.
\end{proposition}

\begin{proof}
All translations of \(\prod_{k_C>1} B_C\) commute with the
\(\Omega_0\)-action in \eqref{eq:markedfib}. They descend to
bijections of that orbit set, acting transitively on the possible
obstruction vectors by \eqref{eq:beta-coordinate}. Every vector
is attained by choosing entries in the product before taking
orbits. At \(k_C=1\) the obstruction quotient is trivial.
This proves uniformity even if the action is not free.
Reduction to \(B_C/t_C B_C\) has target of cardinality
\(|B_C[t_C]|\). Vanishing of all these reductions proves
\eqref{eq:prob}.

For \eqref{eq:burnside}, the number of primitive entries of
\(B_C\) at scale \(k>1\) is \(D_C(k)\), by primary
decomposition and the index of \(\ell B_C\). A translation
fixes all these entries or none, according as the translation
vector vanishes or does not. The orbit-counting lemma on the
product gives the result, with the actual fixed-point
counts retained on \(X_C\) at unchanged blocks.
\end{proof}

In particular the largest divisors are independent in this
marked distribution. With \(\mu\) the M\"obius function,
\begin{equation}\label{eq:p11-display-79}
\Pr(d_C=d)=
 \sum_{j\mid k_C/d}\frac{\mu(j)}{|B_C[dj]|}\quad(d\mid k_C).
\end{equation}
This is inversion of the probabilities \(\Pr(t\mid d_C)\)
in \eqref{eq:prob}. The fraction for which a multiplier \(m\)
allows full division at the increased level on \(C\) is
\([B_C:k_C B_C+B_C[m]]^{-1}\), by
Proposition~\ref{prop:least}. Full division without a further
repetition occurs for every marked representative exactly when
\(\gcd(k_C,|B_C|)=1\) for every block.
\subsection{Forgetting the marking changes proportions}

Let \(\Gamma_{\xi,\kk}\) be the residual group in
Theorem~\ref{thm:cancel}, and write \(D\subseteq F_\xi(\kk)\)
for an invariant event. For a profile specified only up to
the residual group take the union of all translates of the event.
The unmarked proportion is then
\begin{equation}\label{eq:p11-display-80}
\frac{\sum_{\gamma\in\Gamma_{\xi,\kk}}
        |\Fix(\gamma)\cap D|}
      {\sum_{\gamma\in\Gamma_{\xi,\kk}}|\Fix(\gamma)|}.
\end{equation}
The orbit-counting lemma proves this formula, which need not
agree with \eqref{eq:prob}.

For example let \(O=\Z[\omega]\) with
\(\omega=(1+\sqrt{-23})/2\) and take the multiplication triangle
of \(O\) as minimum representative. Its class group is cyclic of
order three. In fact the bound \((2/\pi)\sqrt{23}<4\)
leaves only primes above two or three. Both split, and
\((\omega)=\mathfrak p\mathfrak q\) with
\(\mathfrak p=(2,\omega)\), \(\mathfrak q=(3,\omega)\).
The only possible classes are the identity and the two classes
of \(\mathfrak p,\overline{\mathfrak p}\).
The norm \(x^2+xy+6y^2=(x+y/2)^2+23y^2/4\)
never equals two and equals four only on \(\pm2\).
Thus \(\mathfrak p\) and \(\mathfrak p^2\) are nonprincipal.

At scale \((3,1,1)\), writing \(C=\Pic(O)\), the twist on
\(C^3\) is \((3z,z,z)\). The nine marked classes are therefore
the pairs \((u,v)\in C^2\) of the first coordinate and the
difference of the last two. First-block division by three means
\(u=0\), giving proportion \(3/9\). Field conjugation is the
only nonidentity outer label and acts by \((u,v)\mapsto(-u,-v)\),
since the product of an ideal and its conjugate is principal.
It preserves the reference model. There are five orbits in total
and two on \(u=0\). The unmarked proportion is \(2/5\).

\section*{Acknowledgements}
The authors gratefully acknowledge the assistance of OpenAI ChatGPT and Codex in mathematical exploration, independent checking and preparation of the manuscript.

\bigskip
\noindent\copyright\ Chunqing Liu and Chuyu Liu.
This research manuscript is licensed under the
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons
Attribution 4.0 International License (CC BY 4.0)}.


\clearpage
\begin{thebibliography}{99}
\small\setlength{\itemsep}{0.25em plus 0.05em}\setlength{\parsep}{0pt}
\raggedright

\bibitem{Bass}
H.~Bass, \(K\)-theory and stable algebra,
\emph{Publ. Math. IH\'ES} \textbf{22} (1964), 5--60.
\href{https://doi.org/10.1007/BF02684689}{doi:10.1007/BF02684689}.
See especially \S\S8--9 and \S16, pp.~42--43.

\bibitem{Bhargava}
M.~Bhargava, Higher composition laws I. A new view on Gauss
composition, and quadratic generalizations,
\emph{Ann. of Math.} \textbf{159} (2004), 217--250.
\href{https://doi.org/10.4007/annals.2004.159.217}{doi:10.4007/annals.2004.159.217}.

\bibitem{Drozd}
Y.~A. Drozd, On \(K_0\) of locally finite categories,
\emph{J. Algebra} \textbf{596} (2022), 289--310.
\href{https://doi.org/10.1016/j.jalgebra.2022.01.010}{doi:10.1016/j.jalgebra.2022.01.010}.
We use the author version
\href{https://arxiv.org/abs/2005.14568}{arXiv:2005.14568}.

\bibitem{Guralnick}
R.~M. Guralnick, Power cancellation of modules,
\emph{Pacific J. Math.} \textbf{124} (1986), no.~1, 131--146.
\href{https://msp.org/pjm/1986/124-1/pjm-v124-n1-p08-s.pdf}{Journal text}.

\bibitem{GuralnickLevy}
R.~M. Guralnick and L.~S. Levy, Cancellation and direct
summands in dimension 1,
\emph{J. Algebra} \textbf{142} (1991), 310--347.
\href{https://doi.org/10.1016/0021-8693(91)90310-5}{doi:10.1016/0021-8693(91)90310-5}.

\bibitem{HaefnerHolcomb}
J.~Haefner and T.~Holcomb, The Picard group of a structural
matrix algebra, \emph{Linear Algebra Appl.} \textbf{304} (2000),
69--101.
\href{https://doi.org/10.1016/S0024-3795(99)00200-1}{doi:10.1016/S0024-3795(99)00200-1}.

\bibitem{Jacobinski}
H.~Jacobinski, Genera and decompositions of lattices over orders,
\emph{Acta Math.} \textbf{121} (1968), 1--29.
\href{https://doi.org/10.1007/BF02391907}{doi:10.1007/BF02391907}.

\bibitem{Krause}
H.~Krause, Krull--Schmidt categories and projective covers.
Author version
\href{https://arxiv.org/abs/1410.2822}{arXiv:1410.2822}.

\bibitem{LevyRobsonStafford}
L.~S. Levy, J.~C. Robson and J.~T. Stafford, \emph{Hidden matrices}, Proc. London Math. Soc. (3) \textbf{69} (1994), 277--308.
\href{https://doi.org/10.1112/plms/s3-69.2.277}{doi:10.1112/plms/s3-69.2.277}.

\bibitem{P9}
C.~Liu and C.~Liu, \emph{Compatible Lattices and Rectangular Amplifications of Integral Composition Tensors},
Hexagon (2026), \href{https://hexagonmath.org/2612.10575v1}{2612.10575v1}.

\bibitem{P10}
C.~Liu and C.~Liu, \emph{Intrinsic Supports and Persistent Arithmetic Cycle Obstructions in Integral Composition Tensor Networks},
Hexagon (2026), \href{https://hexagonmath.org/2612.10712v1}{2612.10712v1}.

\bibitem{ODorney}
E.~O'Dorney, Rings of small rank over a Dedekind domain and
their ideals. Author version
\href{https://arxiv.org/abs/1508.02777}{arXiv:1508.02777}.

\bibitem{SmertnigVoight}
D.~Smertnig and J.~Voight, Definite orders with locally free
cancellation, \emph{Trans. London Math. Soc.} \textbf{6} (2019),
53--86.
\href{https://doi.org/10.1112/tlm3.12019}{doi:10.1112/tlm3.12019}.
\href{https://jvoight.github.io/articles/defcancel-fixed-errata-101422.pdf}{Corrected author text}.

\bibitem{Swan}
R.~G. Swan, Projective modules over group rings and maximal
orders, \emph{Ann. of Math.} \textbf{76} (1962), 55--61.

\bibitem{Voight}
J.~Voight, \emph{Quaternion Algebras}, Graduate Texts in
Mathematics 288, Springer, 2021.
\href{https://jvoight.github.io/quat.html}{Corrected versions and errata}.

\bibitem{Weibel}
C.~A. Weibel, \emph{The \(K\)-book. An Introduction to Algebraic
\(K\)-theory}, Graduate Studies in Mathematics 145, American
Mathematical Society, 2013. Author versions of
\href{https://sites.math.rutgers.edu/~weibel/Kbook/Kbook.I.pdf}{Chapter~I}
and
\href{https://sites.math.rutgers.edu/~weibel/Kbook/Kbook.II.pdf}{Chapter~II}.

\bibitem{Wilson}
J.~B. Wilson, On automorphisms of groups, rings, and algebras,
\emph{Comm. Algebra} \textbf{45} (2017), 1452--1478.
\href{https://doi.org/10.1080/00927872.2016.1175617}{doi:10.1080/00927872.2016.1175617}.
References use the preprint \emph{Skolem--Noether for nilpotent
products}, \href{https://arxiv.org/abs/1507.04406}{arXiv:1507.04406}.

\bibitem{Yu}
C.-F.~Yu, Notes on locally free class groups,
\emph{Bull. Inst. Math. Acad. Sinica (N.S.)} \textbf{12} (2017),
125--139.
\href{https://doi.org/10.21915/BIMAS.2017202}{doi:10.21915/BIMAS.2017202}.
All section, theorem and equation numbers here refer to the
author version \href{https://arxiv.org/abs/1506.04697}{arXiv:1506.04697}.
\end{thebibliography}
\end{document}